\makeatletter
\@ifundefined{newcounteralias}{}{%
  \AddToHook{package/thm-restate/after}{%
    \renewcommand\thmt@autorefsetup{%
      \@xa\def\csname\thmt@envname autorefname\@xa\endcsname\@xa{\thmt@thmname}%
    }%
  }%
}
\makeatother
\newif\ifC
\Cfalse  

\ifC
  \documentclass[a4paper,USenglish,cleveref,autoref,thm-restate,anonymous]{lipics-v2021}
\else
  \documentclass[11pt]{article}
  \usepackage{iftex}
  \ifPDFTeX\usepackage[T1]{fontenc}\usepackage{lmodern}\fi
  \usepackage[margin=1in]{geometry}
  \usepackage{amsmath}
  \usepackage{amsthm}
  \usepackage{thmtools,thm-restate}
  \usepackage{graphicx}
  \usepackage[hidelinks]{hyperref}
  \usepackage[nameinlink]{cleveref}
  \newtheorem{theorem}{Theorem}[section]
  \newtheorem{lemma}[theorem]{Lemma}
  \newtheorem{corollary}[theorem]{Corollary}
  \theoremstyle{definition}
  \newtheorem{definition}[theorem]{Definition}
  \theoremstyle{remark}
  \newtheorem{remark}[theorem]{Remark}
  \newtheorem{claim}{Claim}
  \theoremstyle{plain}
\fi

\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{multirow}
\usepackage{makecell}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.pathmorphing,decorations.pathreplacing,calc,shapes.geometric}
\usepackage[linesnumbered,ruled,vlined,algo2e]{algorithm2e}
\usepackage{clipboard}
\usepackage{xcolor}

\definecolor{figureblue}{RGB}{33,79,108}
\tikzset{
  gate vertex/.style={circle,draw=black!80,fill=white,inner sep=0pt,minimum size=5.8mm},
  group vertex/.style={circle,draw=figureblue,fill=figureblue,text=white,inner sep=0pt,minimum size=5.8mm},
  target vertex/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt},
  example arc/.style={-{Stealth[length=1.7mm,width=1.2mm]},draw=black!75,line width=0.55pt},
  highlighted arc/.style={example arc,draw=figureblue,line width=1.25pt}
}

\ifC\let\paragraph\subparagraph\fi

\newtheorem{question}{Question}
\crefname{question}{Question}{Questions}
\crefname{claim}{Claim}{Claims}
\crefname{algocf}{Algorithm}{Algorithms}
\Crefname{algocf}{Algorithm}{Algorithms}

\newcommand{\Reminder}[1]{%
\par\vspace{0.5em}
\noindent\textbf{Reminder of~\Cref{#1}.} \textit{\Paste{#1}}
\par\vspace{0.5em}}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Ot}{\widetilde{O}}

\DeclareMathOperator{\ecc}{ecc}

\title{Computing the Diameter Faster in Weighted Minor-Free Digraphs}
\ifC
\titlerunning{Computing the Diameter Faster in Weighted Minor-Free Digraphs}
\author{Anonymous}{Anonymous affiliation}{}{}{}
\authorrunning{Anonymous}
\Copyright{Anonymous}
\hideLIPIcs
\else
\author{Avi Kadria\thanks{Department of Computer Science, Bar-Ilan University, Ramat Gan 5290002, Israel.}}
\date{}
\fi

\begin{document}
\ifC\else\pagenumbering{alph}\fi
\maketitle
\begin{abstract}
For every fixed $h\ge5$, we give a deterministic algorithm that computes all eccentricities, and hence the diameter, of an $n$-vertex $K_h$-minor-free digraph in $\Ot(n^{2-1/(2h-4)})$ time.
Our algorithm allows real edge weights with no negative cycle and improves on the $\Ot(n^{2-1/(2h-2)})$ Las Vegas algorithm of Zheng~[ESA'26] for positive real weights.
For example, for $K_6$-minor-free digraphs, we get $\Ot(n^{15/8})$ time, which improves upon the previously known $\Ot(n^{19/10})$.

Within the same time bound, we can preprocess the graph to return the $q$-th smallest distance from a query vertex in $\Ot(n^{1-1/(2h-4)})$ time for any given rank $q$.
Thus we can answer one such query per vertex in $\Ot(n^{2-1/(2h-4)})$ total time.
\end{abstract}
\ifC\else
\thispagestyle{empty}
\clearpage
\pagenumbering{arabic}
\fi

\section{Introduction}\label{sec:intro}

The diameter of a graph is the largest distance between two vertices, and computing it together with the eccentricity $\ecc(u)=\max_{y\in V}d(u,y)$ of every vertex is a basic distance problem.
Running Dijkstra's algorithm from every vertex solves it in $\Ot(n^2)$ time in sparse $n$-vertex graphs with non-negative edge weights.\footnote{We write $\Ot(\cdot)$ to suppress factors polylogarithmic in $n$.}
Roditty and Vassilevska Williams~\cite{roditty2013fast} showed that, under the Strong Exponential Time Hypothesis, no $O(n^{2-\eps})$-time algorithm computes the diameter of sparse unweighted undirected graphs, for any $\eps>0$.
Hence a faster algorithm has to use the structure of the input.

Throughout the paper, $h\ge5$ is a fixed integer, and the graphs are $K_h$-minor-free.
This means that no sequence of vertex deletions, edge deletions and edge contractions in the underlying undirected graph produces $K_h$.
Hidden constants may depend on $h$.
Such graphs have $O(n)$ edges (\Cref{lem:sparse}).
For $h\le4$ they have treewidth at most $2$, and for undirected graphs of bounded treewidth the eccentricities are computed in near-linear time~\cite{cabello2009treewidth,abboud2016approximation,bringmann2020multivariate}.

\paragraph{Known results.}
For planar digraphs with real edge weights, Cabello~\cite{cabello2018subquadratic} obtained a randomized $\Ot(n^{11/6})$-time algorithm.
Gawrychowski, Kaplan, Mozes, Sharir, and Weimann~\cite{gawrychowski2021voronoi} improved it to deterministic $\Ot(n^{5/3})$ time.
Zheng and Prigan~\cite{zheng2026faster} obtained $\Ot(n^{3/2})$.

For $K_h$-minor-free graphs, truly subquadratic algorithms rely on set systems of bounded VC dimension, namely balls or distance patterns.
Ducoffe, Habib, and Viennot~\cite{ducoffe2022diameter} gave the first such algorithm for unweighted undirected graphs, with a running time of $\Ot(n^{2-1/2^{O(h)}})$.
Le and Wulff-Nilsen~\cite{le2024vc} reduced the exponent to $2-\frac1{3h-1}$ for unweighted undirected graphs.
Karczmarz and Zheng~\cite{karczmarz2025subquadratic} obtained $\Ot(n^{2-1/(3h-2)})$ for unweighted digraphs.
Chan, Chang, Gao, Kisfaludi-Bak, Le, and Zheng~\cite{chan2025diameter} obtained $\Ot(n^{2-1/(2h-2)})$ for unweighted undirected graphs with a Las Vegas algorithm.
Finally, Zheng~\cite{zheng2026realweighted} reached the same exponent for digraphs with positive real edge weights.

\begin{question}\label{q:main}
Can the exponent $2-\frac1{2h-2}$ be improved for $K_h$-minor-free graphs, with or without weights?
\end{question}

We answer \Cref{q:main} in the affirmative, for digraphs with non-negative real edge weights.

\begin{theorem}[Eccentricities]\label{thm:main}\Copy{thm:main}{%
There is a deterministic algorithm that computes all eccentricities of an $n$-vertex $K_h$-minor-free digraph with non-negative real edge weights in $\Ot(n^{2-1/(2h-4)})$ time.}
\end{theorem}

In particular, the diameter and the radius are computed in the same time.
The eccentricity of $u$ is $+\infty$ if some vertex is unreachable from $u$.

The exponent $2-\frac1{2h-4}$ replaces the exponent $2-\frac1{2h-2}$ of Zheng~\cite{zheng2026realweighted}, whose algorithm is Las Vegas and is stated for positive real weights.
For example, for $K_6$-minor-free graphs the running time is $\Ot(n^{15/8})$ instead of $\Ot(n^{19/10})$, and for $K_5$-minor-free graphs it is $\Ot(n^{11/6})$ instead of $\Ot(n^{15/8})$.
Planar digraphs, which are $K_5$-minor-free, admit the faster $\Ot(n^{3/2})$-time algorithm of Zheng and Prigan~\cite{zheng2026faster}.
Since weighted digraphs include unweighted and undirected graphs, \Cref{thm:main} also improves the unweighted bound of Chan et al.~\cite{chan2025diameter} and all other unweighted bounds in \Cref{tab:known}.

\begin{table}[t]
\centering
\begin{tabular}{llll}
\toprule
Graphs & Edge weights & Running time & Reference \\
\midrule
\multirow{3}{*}{Planar digraphs} & \multirow{3}{*}{real}
    & $\Ot(n^{11/6})$ & \cite{cabello2018subquadratic} \\
  & & $\Ot(n^{5/3})$ & \cite{gawrychowski2021voronoi} \\
  & & $\Ot(n^{3/2})$ & \cite{zheng2026faster} \\
\midrule
\multirow{3}{*}{$K_h$-minor-free graphs} & \multirow{3}{*}{unweighted}
    & $\Ot(n^{2-1/2^{O(h)}})$ & \cite{ducoffe2022diameter} \\
  & & $\Ot(n^{2-1/(3h-1)})$ & \cite{le2024vc} \\
  & & $\Ot(n^{2-1/(2h-2)})$ & \cite{chan2025diameter} \\
\midrule
\multirow{3}{*}{$K_h$-minor-free digraphs} & unweighted
    & $\Ot(n^{2-1/(3h-2)})$ & \cite{karczmarz2025subquadratic} \\
\cmidrule(lr){2-4}
  & positive real
    & $\Ot(n^{2-1/(2h-2)})$ & \cite{zheng2026realweighted} \\
  & non-negative real & $\Ot(n^{2-1/(2h-4)})$ & \Cref{thm:main} \\
\bottomrule
\end{tabular}
\caption{Exact eccentricities and diameter in sparse graphs. The middle block is for undirected graphs.}
\label{tab:known}
\end{table}

\paragraph{Idea.}
Zheng~\cite{zheng2026realweighted} processes an $r$-division of the graph into small pieces with few boundary vertices in total.
Outside its piece, the vertices within a given distance from a vertex are then a union of balls around the boundary vertices of the piece.
The exponent is governed by the dual VC dimension of these balls, which is at most $h-1$ in $K_h$-minor-free graphs, so that $k$ balls split the vertices into $O(k^{h-1})$ classes~\cite{chepoi2007covering,bousquet2015vc,karczmarz2025subquadratic,zheng2026realweighted}.

In each piece, we collect the interior components that have the same out-neighbors on the boundary into a \emph{group} $X$, and call these out-neighbors the \emph{gates} of $X$.
A shortest path from a vertex $u\in X$ leaves $X$ for the last time through a gate.
So the distances from $u$ to the rest of the graph are determined by balls of $G-X$ around the gates, with radii shifted by the distances from $u$ to the gates.
A component of $X$ is adjacent to all these centers and serves as an extra branch set of a minor.
Hence these balls have dual VC dimension at most $h-2$, and this bound is tight.

For each group we deterministically order the vertices outside $X$ so that every ball around a gate in $G-X$ is a union of few intervals.
Merging the intervals for a trial radius $L$ counts the vertices outside $X$ within distance $L$ of $u$.
Adding the count inside $X$ tells us whether the requested distance is at most $L$.
This replaces the random witnesses of Zheng~\cite{zheng2026realweighted}, which raise a lower bound on $\ecc(u)$.

\paragraph{Distance ranks.}
The same algorithm computes more than eccentricities: for every $u$, it computes a prescribed rank in the sorted list of the $n$ distances $d(u,y)$.

\begin{corollary}[Distance ranks]\label{cor:ranks}\Copy{cor:ranks}{%
Given an integer $q_u\in\{1,\dots,n\}$ for every vertex $u$ of an $n$-vertex $K_h$-minor-free digraph with non-negative real edge weights, there is a deterministic algorithm that computes the $q_u$-th smallest of the $n$ distances $d(u,y)$, $y\in V$, counted with multiplicity and equal to $+\infty$ if fewer than $q_u$ of them are finite, for every $u$ in $\Ot(n^{2-1/(2h-4)})$ time.}
\end{corollary}

Taking $q_u=n$ gives the eccentricities, and $q_u=\lceil n/2\rceil$ gives the median distance of every vertex.
The ranks can also be queried online.

\begin{corollary}[Rank queries]\label{cor:online-ranks}\Copy{cor:online-ranks}{%
An $n$-vertex $K_h$-minor-free digraph with non-negative real edge weights can be preprocessed deterministically in $\Ot(n^{2-1/(2h-4)})$ time, such that given a vertex $u$ and an integer $q\in\{1,\dots,n\}$, the $q$-th smallest of the $n$ distances $d(u,y)$, $y\in V$, is computed in $\Ot(n^{1-1/(2h-4)})$ time.}
\end{corollary}

The algorithm also handles negative edge weights when there is no negative cycle (\Cref{cor:signed}).

\paragraph{Related work.}
The exact diameter of planar graphs was also studied in~\cite{wulff2008wiener,li2019planar,abboud2023voronoi,fredslund2026tight}, and of graphs of bounded Euler genus in~\cite{kluk2025faster}.
Approximation algorithms for the diameter of planar and minor-free graphs appear in~\cite{weimann2015approximating,chan2019faster,wlodarczyk2025beyond,AnKMR26diameter}.
Exact distance oracles for planar graphs, based on similar tools, appear in~\cite{cohen2017fast,gawrychowski2018better,fredslund2021truly,long2021planar,charalampopoulos2023almost}.

Subquadratic algorithms for the diameter and related eccentricity problems are known in many other graph classes~\cite{corneil2001diameter,coudert2019fully,ducoffe2021split,ducoffe2021story,ducoffe2022hub,ducoffe2022obstructions,berge2024median,dragan2024alphai,dragan2025helly,dragan2026certificates}.
For geometric intersection graphs, the diameter was studied in~\cite{bringmann2022subquadratic,duraj2024better,chang2024diameter,deBergJL26pseudodisk}.
In general graphs, approximation algorithms and conditional lower bounds for the diameter and the eccentricities appear in~\cite{aingworth1999fast,DBLP:conf/soda/ChechikLRSTW14,CairoGR16,Dahlgaard16,dalirrooyfard2019tight,backurs2021toward,abboud2023diameter,AbboudGV23,dalirrooyfard2025hardness,kirkpatrick2026diameter}.

Related shortest-path problems were studied as well: single-source shortest paths~\cite{thorup1999undirected,duan2023randomized,haeupler2024universal,duan2025breaking,yan2026lossless,duan2026faster,KadriaR26sssp}, $n$-pairs shortest paths~\cite{DBLP:conf/focs/DalirrooyfardJW22,DBLP:conf/soda/ChechikHL25,kadria2026improved}, distance oracles~\cite{DBLP:journals/jacm/ThorupZ05,DBLP:conf/focs/SommerVY09,DBLP:conf/stoc/Chechik15,DBLP:conf/soda/ChechikZ22,DBLP:journals/siamcomp/ElkinS26,KadriaR25new,KadriaR25faster,KadriaR26pivot,ChechikKLRlevels}, and the girth~\cite{DBLP:conf/soda/RodittyW12,DahlgaardKS17a,DalirrooyfardW20,DBLP:journals/siamdm/Ducoffe21,kadria2022algorithmic,kadria2026improvedsicomp,kadria2026tighter,kadriadetgirth2026}.

\paragraph{Organization.}
\Cref{sec:prelims} contains the preliminaries.
\Cref{sec:overview} gives a technical overview.
\Cref{sec:groups} defines groups, bounds their total number of boundary neighbors, and shows that shortest paths leave a group through these neighbors.
\Cref{sec:dimension} bounds the dual VC dimension of the balls in $G-X$ by $h-2$ and shows that this bound is tight.
\Cref{sec:orderings} constructs one ordering per group in which every ball has few runs.
\Cref{sec:algorithm} presents the algorithm, proves \Cref{thm:main,cor:ranks,cor:online-ranks}, and treats negative weights.
\Cref{sec:conclusion} discusses open problems.
\Cref{sec:tightness} shows that the running-time analysis of the algorithm is tight.

\section{Preliminaries}\label{sec:prelims}
\paragraph{Graphs.}
Let $G=(V,E)$ be a digraph with $n=|V|$ and edge weights $w:E\to\RR_{\ge0}$, such that the underlying undirected graph is $K_h$-minor-free.
Undirected graphs are the case where every edge is bidirected.
We use the real RAM model, in which additions and comparisons of weights take constant time.

For a subgraph $H$, let $d_H(x,y)$ be the directed distance from $x$ to $y$ in $H$.
If $y$ is not reachable from $x$ in $H$, then $d_H(x,y)=+\infty$.
The eccentricity $\ecc(u)=\max_yd(u,y)$ is $+\infty$ if some vertex is unreachable from $u$.
Let $d=d_G$.
The \emph{ball} of radius $t\in\RR$ around $b\in V(H)$ is $N^t_H[b]=\{y\in V(H):d_H(b,y)\le t\}$.
For $S\subseteq V$, $G[S]$ is the subgraph induced by $S$, and $N^+(S)$ is the set of out-neighbors of vertices of $S$.

\paragraph{Minors and sparsity.}
Minors always refer to the underlying undirected graph, in which two vertices are adjacent if an edge joins them in either direction.
A $K_k$ minor is a family of $k$ pairwise disjoint connected vertex sets, called \emph{branch sets}, that are pairwise adjacent.

\begin{lemma}[Sparsity~\cite{mader1967homomorphie,kostochka1984lower,thomason2001extremal}]\label{lem:sparse}
Every simple $K_h$-minor-free graph on $N$ vertices has at most $c_hN$ edges, where $c_h=O(h\sqrt{\log h})$.
\end{lemma}

\paragraph{Divisions.}
An \emph{$r$-division} is a family of vertex sets $P\subseteq V$, called \emph{pieces}, such that $|P|=O(r)$, the pieces cover $V$, and both endpoints of every edge lie in a common piece.
The \emph{boundary} $\partial P$ is the set of vertices of $P$ that lie in another piece, and $\mathrm{int}(P)=P\setminus\partial P$.
Every interior vertex of $P$ lies in no other piece, and all its neighbors lie in $P$.

\begin{lemma}[{$r$-division~\cite[Section~1.1]{karczmarz2025subquadratic}, see also~\cite{frederickson1987fast}}]\label{lem:division}
For every $r$, an $r$-division of $G$ with $O(n/r)$ pieces and $|\partial P|=O(\sqrt r)$ for every piece $P$ can be computed deterministically in $\Ot(n^{3/2})$ time.\footnote{Frederickson's boundary-balancing recursion~\cite{frederickson1987fast} can use the deterministic separators of Alon, Seymour, and Thomas~\cite{alon1990separator}, found in $O(n^{1/2}|E|)$ time, which is $O(n^{3/2})$ since $|E|=O(n)$ by \Cref{lem:sparse}.
Each level has $O(n)$ vertex copies, since its pieces are covered by their descendant leaves.
Thus the separator computations take $\Ot(n^{3/2})$ over the logarithmically many levels.}
In particular, $\sum_P|\partial P|=O(n/\sqrt r)$.
\end{lemma}

\paragraph{Set systems.}
Let $\mathcal S$ be a multiset of subsets of a ground set $Y$.
For $S_1,\dots,S_k\in\mathcal S$, two elements of $Y$ are \emph{equivalent} if they belong to the same sets among $S_1,\dots,S_k$.
The \emph{dual shatter function} $\pi^*_{\mathcal S}(k)$ is the maximum number of equivalence classes over all choices of $k$ sets.
The system $\mathcal S$ has \emph{dual shatter dimension} $\beta$ if $\pi^*_{\mathcal S}(k)=O(k^\beta)$.
Distinct sets $S_1,\dots,S_k\in\mathcal S$ are \emph{dual shattered} if for every $T\subseteq\{1,\dots,k\}$ some $y\in Y$ satisfies $\{j:y\in S_j\}=T$.
The \emph{dual VC dimension} of $\mathcal S$ is the largest $k$ for which some $k$ sets are dual shattered.

\begin{lemma}[Sauer--Shelah~\cite{sauer1972density,shelah1972combinatorial}]\label{lem:sauer-shelah}
If $\mathcal S$ has dual VC dimension at most $\beta$, then $\pi^*_{\mathcal S}(k)\le\sum_{j=0}^\beta\binom kj=O(k^\beta)$.
\end{lemma}

\paragraph{Orderings.}
For an ordering $\lambda$ of $Y$ and $S\subseteq Y$, $\mathrm{Rep}_\lambda(S)$ is the set of maximal runs of $S$ in $\lambda$, that is, the maximal sets of elements of $S$ that are consecutive in $\lambda$.

\section{Technical overview}\label{sec:overview}
Our main idea is that \emph{a removed component is an extra branch set}.
If we delete from $G$ a group $X$, that is, interior vertices of a piece whose components all have the same external out-neighbors, then balls of $G-X$ around these out-neighbors determine the distances from $X$ to vertices outside $X$.
Suppose that among $k$ gate balls, each ball contains a vertex belonging to it alone, and each pair contains a vertex belonging to exactly those two balls.
These vertices witness a $K_k$ minor in $G-X$ whose branch sets contain the respective centers.
A component of $X$ is adjacent to all centers, so it is one more branch set.
This lowers by one the dimension of the balls, which determines the exponent of the framework of Zheng~\cite{zheng2026realweighted}.

We recall this framework, which builds on Chan et al.~\cite{chan2025diameter}.
Then, for every group $X$ and $u\in X$, we follow four steps.
\begin{enumerate}
\item Outside $X$, the ball of $u$ is a union of balls of $G-X$ around the gates of $X$.
\item These balls have dual VC dimension at most $h-2$.
\item We build one ordering $\lambda_X$ of $V\setminus X$ in which every such ball has few runs.
\item We count $|N^L_G[u]|$ by merging the runs, and we find $\ecc(u)$ by selection with $O(\log n)$ counts.
\end{enumerate}

\paragraph{Zheng's framework.}
Zheng's algorithm~\cite{zheng2026realweighted} computes an $r$-division, which splits $G$ into pieces of $O(r)$ vertices with $\sum_P|\partial P|=\Ot(n/\sqrt r)$, and runs a shortest-path computation in $G$ from every boundary vertex, at a total cost of $\Ot(n^2/\sqrt r)$.
Every shortest path from $u$ to a vertex $y$ outside the piece $P(u)$ of $u$ stays in $P(u)$ until its first boundary vertex $b$, hence $d(u,y)=\min_{b\in\partial P(u)}\{d_{G[P(u)]}(u,b)+d(b,y)\}$.

To find $\ecc(u)$, the algorithm tests radii $L$, so it needs the ball $N^L_G[u]=\{y:d(u,y)\le L\}$.
By the identity above, this ball is, up to the $O(r)$ vertices of $P(u)$, the union of the balls $N^{L-d_{G[P(u)]}(u,b)}_G[b]$ over $b\in\partial P(u)$.

In $K_h$-minor-free graphs, the dual VC dimension of such balls is at most $h-1$~\cite{karczmarz2025subquadratic,zheng2026realweighted}.
By Sauer--Shelah, $k$ balls then split the vertices into only $O(k^{h-1})$ classes, which lets an ordering give every ball few runs.
The algorithm raises a lower bound on $\ecc(u)$ using random witnesses, that is, randomly chosen vertices $y$ whose distance is a candidate for the bound.
To test whether a union of balls covers $V$, it uses, for the radii of each round, one ordering of $V$ shared by all pieces, in which these balls have few runs on average~\cite{chan2025diameter}.

Our algorithm replaces the random witnesses and the global ordering.
For dimension $\beta$ the exponent is $2-\frac1{2\beta}$, and we lower $\beta$ from $h-1$ to $h-2$ for balls of a suitable kind, which improves $2-\frac1{2h-2}$ to $2-\frac1{2h-4}$.
The shortest paths from the boundary vertices stay, but only for $\ecc(b)$ of boundary vertices and for a distance table of every piece $P$, which stores $d(u,b)$ in $G$ for $u\in P$ and $b\in\partial P$ (\Cref{sec:algorithm}).
It remains to compute $\ecc(u)$ for the other vertices, and this is where groups come in.

\paragraph{Groups and last exits.}
In \Cref{sec:groups}, we make the lower dimension applicable to the algorithm.
A \emph{group} $X$ of a piece $P$ is the union of the weakly connected components of $G[\mathrm{int}(P)]$ that have the same external out-neighbors.
This set $\partial X\subseteq\partial P$ is the set of \emph{gates} of $X$.
The lower dimension holds for balls of $G-X$ around the gates of $X$ (see the paragraph on the extra branch set below), while the balls above are balls of $G$.

For each $u\in X$, we want to express the part of its ball outside $X$ as a union of balls of $G-X$ around the gates.
The last-exit identity of \Cref{lem:last-exit} does this.

For $u\in X$ and $y\notin X$, a shortest path from $u$ to $y$ leaves $X$ for the last time by an edge into a gate $b$.
The part up to $b$ may leave and re-enter $X$ (see \Cref{fig:last-exit}), so its length is the distance $d(u,b)$ in $G$, which is in the distance table of the piece, and the part after $b$ avoids $X$, so it has length $d_{G-X}(b,y)$.
Hence
\[
d(u,y)=\min_{b\in\partial X}\{d(u,b)+d_{G-X}(b,y)\}.
\]
So for $u\in X$, the vertices of $V\setminus X$ within distance $L$ of $u$ are the union of the balls $N^{L-d(u,b)}_{G-X}[b]$ over $b\in\partial X$ with $d(u,b)<+\infty$.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[font=\small,
        heavy arc/.style={example arc,draw=black!60,dash pattern=on 2.5pt off 1.8pt},
        path brace/.style={decorate,decoration={brace,mirror,amplitude=3pt}}]
        \draw[rounded corners=3pt,draw=black!40,fill=black!4]
            (-2.85,-1.42) rectangle (0,1.42);
        \node at (-2.55,1.12) {$P$};
        \node[group vertex] (u) at (-2.08, 0.68) {$u$};
        \node[group vertex] (v) at (-2.08,-0.68) {$v$};
        \node[gate vertex] (b1) at (0, 1.05) {$b_1$};
        \node[gate vertex] (b2) at (0, 0)    {$b_2$};
        \node[gate vertex] (b3) at (0,-1.05) {$b_3$};
        \node[target vertex,label=right:{$y_{12}$}] (y12) at (1.20, 0.53) {};
        \node[target vertex,label=right:{$y_{23}$}] (y23) at (1.20,-0.53) {};
        \node[target vertex,label=right:{$y_{13}$}] (y13) at (2.38, 0)    {};

        \draw[heavy arc] (u) -- (b2);
        \draw[heavy arc] (u) -- (b3);
        \draw[heavy arc] (v) to[bend left=24] (b1);
        \draw[heavy arc] (v) -- (b3);
        \draw[example arc] (b1) -- (y12);
        \draw[example arc] (b2) -- (y12);
        \draw[example arc] (b3) -- (y23);
        \draw[example arc] (b1) to[out=4,in=83] (y13);
        \draw[example arc] (b3) to[out=-4,in=-83] (y13);
        \draw[highlighted arc] (u) -- (b1);
        \draw[highlighted arc] (b1) -- (v);
        \draw[highlighted arc] (v) -- (b2);
        \draw[highlighted arc] (b2) -- (y23);

        \begin{scope}[xshift=3.9cm]
            \node[group vertex] (pu) at (0,0) {$u$};
            \node[gate vertex,label={[font=\footnotesize]above:first exit}] (pb1) at (1.10,0) {$b_1$};
            \node[group vertex] (pv) at (2.20,0) {$v$};
            \node[gate vertex,label={[font=\footnotesize]above:last exit}] (pb2) at (3.30,0) {$b_2$};
            \node[target vertex,label=above:{$y_{23}$}] (py) at (5.45,0) {};
            \draw[highlighted arc] (pu) -- (pb1);
            \draw[highlighted arc] (pb1) -- (pv);
            \draw[highlighted arc] (pv) -- (pb2);
            \draw[highlighted arc] (pb2) -- (py);
            \draw[path brace] (0,-0.46) -- (3.26,-0.46)
                node[midway,below=5pt] {$d(u,b_2)=3$};
            \draw[path brace] (3.34,-0.46) -- (5.45,-0.46)
                node[midway,below=5pt] {$d_{G-X}(b_2,y_{23})=1$};
        \end{scope}
    \end{tikzpicture}
    \caption{The two components of $X=\{u,v\}$ have the same three gates on the boundary of $P$.
    Dashed arcs have weight $7$ and solid arcs have weight $1$.
    The shortest path to $y_{23}$ re-enters $X$ at $v$ and leaves it for the last time at $b_2$.}
    \label{fig:last-exit}
\end{figure}

To keep the total cost low, we process all components of a group together.
They share one graph $G-X$, one set of $|\partial X|$ shortest-path computations in it, each of cost $\Ot(n)$, and one ordering of $V\setminus X$.
Summing the number of out-neighbors over single components can be linear in $n$, which would cost $\Ot(n^2)$ for the shortest-path computations alone.

In contrast, \Cref{lem:grouping} shows $\sum_X|\partial X|=O(\sum_P|\partial P|)=O(n/\sqrt r)$ (see \Cref{fig:groups}).
The reason is that the groups of a piece have pairwise distinct sets $\partial X$, so the bipartite graph between the groups and the boundary vertices of the piece is $K_h$-minor-free with distinct neighborhoods on the group side.
By Reidl et al.~\cite{reidl2019characterising}, there are $O(|\partial P|)$ distinct nonempty gate sets, so by sparsity the graph on their groups and the boundary has $O(|\partial P|)$ edges.
Each edge counts one gate of one group.

\paragraph{A removed component is an extra branch set.}
In \Cref{sec:dimension}, we show that the balls of $G-X$ around the gates of a group $X$ have dual VC dimension at most $h-2$, one less than in $G$.
We first recall the argument of~\cite{chepoi2007covering,le2024vc,karczmarz2025subquadratic} that it is at most $h-1$ in $G$.
Let the balls be $N^{t_j}_G[b_j]$ for $j=1,\dots,k$.
The proof uses only the patterns of single balls and of pairs of balls.

A vertex $v$ joins the Voronoi cell of the ball $j$ that minimizes $d(b_j,v)-t_j$.
The cells are $k$ disjoint connected sets, since a shortest path from a center to a vertex of its cell stays in the cell, and cell $j$ is nonempty because some vertex lies in the ball $j$ and in no other ball.
Two cells are adjacent because of a vertex in exactly these two balls, since the shortest paths from the two centers to it stay in the union of the two cells, and the path from the center whose cell does not contain this vertex has an edge between the cells.
So the cells are the branch sets of a $K_k$ minor and $k\le h-1$.

The new step is an extra branch set outside $G-X$.
Take balls $N^{t_j}_{G-X}[b_j]$ with gates $b_j$, such that some vertices of $G-X$ realize every single and pair pattern.
As above, their Voronoi cells in $G-X$ form a $K_k$ minor whose $j$-th branch set contains $b_j$.
Every component $C$ of $X$ has $\partial X$ as its external out-neighbors, so $C$ is adjacent to every center $b_j$, hence to all $k$ branch sets.
It is connected and disjoint from the cells, which lie in $G-X$.
So $C$ is an extra branch set, and $G$ has a $K_{k+1}$ minor (see \Cref{fig:extra-branch} and \Cref{lem:removed-component}).

For example, in \Cref{fig:extra-branch} the three gate balls have radius one.
Each gate $b_i$ lies only in its own ball, and each target $y_{ij}$ lies in exactly the balls of $b_i$ and $b_j$.
The target $y_{12}$ is assigned to the cell of $b_1$ by the index tie-break, so the arc from $b_2$ to $y_{12}$ joins the first two cells.

Since $G$ has no $K_h$ minor, $k+1\le h-1$, so the dimension is at most $h-2$ (\Cref{cor:dimension}), and this bound is tight (\Cref{rem:tight-dimension}).
In planar graphs, Li and Parter~\cite{li2019planar} bound the VC dimension of the distance patterns of vertices on one face.
A removed component plays the role of a vertex placed inside such a face and joined to all its vertices, and the grouping is what makes it adjacent to all centers.
By Sauer--Shelah, $k$ such balls split $V\setminus X$ into $O(k^{h-2})$ classes, which is the bound that the orderings use.

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[font=\small,
        cell/.style={rounded corners=4pt,draw=black!45,line width=0.45pt}]
        \path[cell,fill=figureblue!8] (-2.40,-0.02) -- (-2.40,0.48)
            -- (-0.48,1.98) -- (0.48,1.98) -- (2.40,0.48) -- (2.40,-0.02) -- cycle;
        \path[cell,fill=black!9] (-3.96,-1.96) rectangle (0.57,-0.92);
        \path[cell,fill=black!3] (2.59,-1.96) rectangle (3.91,-0.92);
        \node at (0.65, 0.40) {$\mathrm{Cell}_1$};
        \node at (-1.95,-1.68) {$\mathrm{Cell}_2$};
        \node at (3.25,-1.68) {$\mathrm{Cell}_3$};

        \node[gate vertex] (b1) at (0,1.56) {$b_1$};
        \node[gate vertex] (b2) at (-3.25,-1.25) {$b_2$};
        \node[gate vertex] (b3) at (3.25,-1.25) {$b_3$};
        \node[target vertex,label=above left:{$y_{12}$}] (y12) at (-1.65,0.20) {};
        \node[target vertex,label=above right:{$y_{13}$}] (y13) at (1.65,0.20) {};
        \node[target vertex,label=below:{$y_{23}$}] (y23) at (0,-1.25) {};
        \draw[example arc] (b1) -- (y12);
        \draw[highlighted arc] (b2) -- (y12);
        \draw[example arc] (b1) -- (y13);
        \draw[example arc] (b3) -- (y13);
        \draw[example arc] (b2) -- (y23);
        \draw[example arc] (b3) -- (y23);

        \node[group vertex] (u) at (0,-0.48) {$u$};
        \foreach \gate in {b1,b2,b3}
            \draw[draw=black!65,line width=0.65pt] (u) -- (\gate);
    \end{tikzpicture}
    \caption{The cells of three balls of $G-X$ are pairwise adjacent (bold arc: cells $2$ and $1$), and $C=\{u\}$ is adjacent to all three centers, which gives a $K_4$ minor.}
    \label{fig:extra-branch}
\end{figure}

\paragraph{One deterministic ordering per group.}
In \Cref{sec:orderings}, we construct the orderings that replace the single global ordering above.
The balls of different groups are balls of different graphs $G-X$, and \Cref{cor:dimension} bounds the dimension only for the balls of one fixed $G-X$.
So every group $X$ gets its own ordering $\lambda_X$ of $V\setminus X$.
Let $\beta=h-2$.
We need that \emph{every} ball of $G-X$ around a gate is a union of few runs of $\lambda_X$, not only on average, since every vertex of $X$ must compute the size of the union of all $|\partial X|$ balls, with radii that differ between vertices.
We construct $\lambda_X$ with $O(n^{1-1/\beta}\log n)$ runs for every ball $N^t_{G-X}[b]$ with $b\in\partial X$ and every radius $t$, deterministically in $\Ot(n|\partial X|)$ time (\Cref{lem:prefix-ordering}).

Such orderings exist by the classical results on spanning paths with low crossing number~\cite{chazelle1989quasi,welzl1992spanning}, and our contribution is the fast deterministic construction.
Randomly sampled sets, as in Chan et al.~\cite[Lemma~2.10]{chan2025diameter}, give few runs only on average over the sets, with high probability.
We replace the sampling by a greedy choice and reuse their recursion on representatives, in which the classes of a level are replaced by one representative each and the representatives are ordered at the next level.

We describe one level, whose ground set $Z$ has $M$ elements ($Z=V\setminus X$ at the top level) and starts as a single class.
We want at most $M/2$ classes, since the recursion keeps one representative from each.
We also want to list each class consecutively while adding few crossings for every ball $S$.
Inside a class each crossing uses a vertex on its smaller side, so we keep track of the total size of these sides, $D(S)=\sum_C\min\{|C\cap S|,|C\setminus S|\}$.

While some ball has $D(S)>M/\rho$, we split every class along a ball $S$ with the largest $D(S)$, where $\rho$ is fixed below.
Refining the partition along one chosen ball decreases $\sum_C|C|\log|C|$ by more than $M/\rho$.
This sum is at most $M\log M$ at the start and stays non-negative, so at most $\rho\log M$ balls are chosen.
The classes are the membership patterns of the chosen balls, so there are $O((\rho\log M)^\beta)$ of them, which is at most $M/2$ for $\rho\approx M^{1/\beta}/\log n$.

Given the classes, we order them as follows.
The at most $M/2$ representatives form the ground set of the next level, whose ordering gives the order of the classes, and every class is listed contiguously with its representative first.

We now count the runs (see \Cref{fig:ordering-level}).
Call a pair of consecutive elements a crossing of $S$ if exactly one of them lies in $S$.
Inside the classes there are at most $2D(S)$ crossings, since each element of the smaller side of a class adds at most two.
Between consecutive classes there are at most $D(S)$ more, one for every class that $S$ splits and that contributes at least $1$ to $D(S)$, besides the crossings of the representatives at the next level.
So a level adds at most $3D(S)\le3M/\rho=O(M^{1-1/\beta}\log n)$ crossings to every ball.
The sizes halve from level to level, so every ball has $O(n^{1-1/\beta}\log n)$ crossings, and hence runs, in total.

It remains to build $\lambda_X$ fast, since the greedy rule looks at all balls.
For each gate $b$, the balls $N^t_{G-X}[b]$ over all $t$ are the prefixes of one list, namely the vertices of $V\setminus X$ sorted by distance from $b$ in $G-X$.
We maintain $D$ for all prefixes of a list in one segment tree per gate.

When a class is split, only the elements of the smaller side get a new class, and each element changes class $O(\log n)$ times per level, since its class at least halves each time.
This gives the ordering in $\Ot(n|\partial X|)$ time.
Summed over the groups, the total time is
\[
\Ot\Big(n\sum_{X}|\partial X|\Big)=\Ot\Big(\frac{n^2}{\sqrt r}\Big),
\]
which equals the cost of the shortest-path computations in the graphs $G-X$.

\paragraph{Counting and selecting.}
It remains to compute, for every $u\in X$, its $q_u$-th smallest distance, which is $\ecc(u)$ for $q_u=n$.
In \Cref{sec:algorithm}, a vertex $u\in X$ compares $q_u$ with the count $|N^L_G[u]|$ for a candidate radius $L$.
The ball $N^{L-d(u,b)}_{G-X}[b]$ is a prefix of the list of $b$, and its $p$ runs in $\lambda_X$ are found in $\Ot(1+p)$ time by descending a tree over $\lambda_X$ that stores the minimum and maximum of $d_{G-X}(b,\cdot)$ on every interval.
Each ball has $\Ot(n^{1-1/\beta})$ runs, and merging the runs of the $|\partial X|$ balls counts the vertices outside $X$ (see \Cref{fig:gate-runs}).
A binary search in the sorted distances from $u$ to $X$ counts the vertices of $X$, so the count costs $\Ot(1+|\partial X|\,n^{1-1/\beta})$ (\Cref{lem:counting}).

\begin{figure}[t]
    \centering
    \begin{tikzpicture}[x=1.02cm,y=0.55cm,font=\small,
        run/.style={rounded corners=2pt,draw=black!55,fill=black!9,line width=0.5pt},
        union run/.style={run,draw=figureblue,fill=figureblue!18}]
        \node[anchor=east] at (0.40,3) {$\lambda_X$};
        \node[anchor=east] at (0.40,2) {$N^{3}_{G-X}[b_1]$};
        \node[anchor=east] at (0.40,1) {$N^{1}_{G-X}[b_2]$};
        \node[anchor=east] at (0.40,0) {union};
        \foreach \column/\vertex in {1/b_1,2/y_{12},3/b_2,4/b_3,5/y_{13},6/y_{23}}
            \node at (\column,3) {$\vertex$};
        \foreach \column in {1,...,6}
            \draw[black!18] (\column,2.60) -- (\column,-0.36);
        \foreach \row/\first/\last/\runstyle in
            {2/1/2/run,2/5/5/run,1/2/3/run,1/6/6/run,0/1/3/union run,0/5/6/union run} {
            \path[\runstyle] (\first-0.32,\row-0.26) rectangle (\last+0.32,\row+0.26);
            \foreach \column in {\first,...,\last}
                \fill (\column,\row) circle[radius=1.25pt];
        }
    \end{tikzpicture}
    \caption{At $L=4$ in \Cref{fig:last-exit}, the remaining radius is $3$ at $b_1$ and $1$ at $b_2$.
    Since $d(u,b_3)=7$, the third ball is empty. The union covers $3+2$ vertices in two runs.
    Including $u,v\in X$ gives $|N^4_G[u]|=7$.}
    \label{fig:gate-runs}
\end{figure}

It remains to choose $L$.
Instead of a random witness, we find the $q_u$-th smallest distance by selection (\Cref{lem:selection}).
For every gate $b$, the sorted list of the distances $d_{G-X}(b,y)$, shifted by $d(u,b)$, has entries that are at least $d(u,y)$, and by \Cref{lem:last-exit}, for every $y\notin X$ the list of the gate where a shortest path from $u$ to $y$ last leaves $X$ has equality at $y$.
The sorted distances from $u$ to $X$ are a further list.
The lists contain overestimates, but the count at $L$ equals the number of true distances at most $L$, so it says whether the $q_u$-th smallest distance is at most $L$.

We take the middle entry of each remaining list range and choose their weighted median, giving each middle entry the weight of its range~\cite{frederickson1982complexity}.
On either outcome of the count, we discard at least half the entries from ranges containing at least half the remaining candidates.
This leaves at most three quarters of the candidates for the next count, so $O(\log n)$ counts suffice.

\paragraph{The exponent and the corollaries.}
Increasing $r$ reduces the total number of gates for which we build distance lists and orderings.
It also allows more sources in each group, and each source uses every gate of its group when counting.

Since $|X|=O(r)$, there are $\sum_X|X||\partial X|=O(r)\sum_X|\partial X|=\Ot(n\sqrt r)$ pairs of a vertex and a gate, and each costs $\Ot(n^{1-1/\beta})$ in each of the $O(\log n)$ counts.
The shortest-path computations and the orderings cost $\Ot(n^2/\sqrt r)$.
For $r=n^{1/\beta}$ and $\beta=h-2$ the two terms are equal:
\[
\frac{n^2}{\sqrt r}\;=\;n\sqrt r\cdot n^{1-1/\beta}\;=\;n^{2-\frac{1}{2\beta}}=n^{2-\frac1{2h-4}}.
\]
This is the running time of \Cref{thm:main}.

Selecting other ranks $q_u$ gives \Cref{cor:ranks}.
The orderings and the sorted lists do not depend on $q_u$, so they are built once.
A query is a pair $(u,q)$ of a vertex and a rank.
For $u\in X$ it uses the $|\partial X|=O(\sqrt r)$ lists of $u$ and $O(\log n)$ counts, so it takes $\Ot(\sqrt r\,n^{1-1/\beta})=\Ot(n^{1-\frac{1}{2h-4}})$ time (\Cref{cor:online-ranks}).

\section{Groups and last exits}\label{sec:groups}
We fix an $r$-division of $G$ and partition the interior of every piece into groups.

\begin{definition}[Groups and gates]\label{def:group}
Let $P$ be a piece.
A \emph{component} of $P$ is a weakly connected component $C$ of $G[\mathrm{int}(P)]$.
A \emph{group} of $P$ is the union $X$ of all components $C$ of $P$ with the same set $N^+(C)\setminus C$, and this common set is denoted $\partial X\subseteq\partial P$ and called the set of \emph{gates} of $X$ (\Cref{fig:groups}\textbf{(a)}).
Let $\mathcal X$ be the set of all groups of all pieces.
A component of $X$ is a component of $P$ contained in $X$.
\end{definition}

\colorlet{groupb}{orange!80!black}
\colorlet{groupc}{green!50!black}
\begin{figure}[t]
    \centering
    \begin{tikzpicture}[font=\small,
        component/.style={group vertex,minimum size=4.2mm},
        incidence/.style={draw=black!65,line width=0.55pt}]
        \begin{scope}
            \draw[rounded corners=3pt,draw=black!40,fill=black!4]
                (-3.05,-2.05) rectangle (0,2.05);
            \node at (-2.72,1.76) {$P$};
            \node[gate vertex] (b1) at (0, 1.50) {$b_1$};
            \node[gate vertex] (b2) at (0, 0.50) {$b_2$};
            \node[gate vertex] (b3) at (0,-0.50) {$b_3$};
            \node[gate vertex] (b4) at (0,-1.50) {$b_4$};
            \node[component] (c1) at (-2.05, 1.20) {};
            \node[component] (c2) at (-2.05, 0.20) {};
            \node[component,draw=groupb,fill=groupb] (c3) at (-2.05,-0.80) {};
            \node[component,draw=groupc,fill=groupc] (c4) at (-1.05,-1.65) {};
            \node[text=figureblue] at (-2.62,0.70) {$X_1$};
            \node[text=groupb] at (-2.62,-0.80) {$X_2$};
            \node[text=groupc] at (-1.55,-1.65) {$X_3$};
            \foreach \c in {c1,c2}
                \foreach \b in {b1,b2,b3}
                    \draw[example arc] (\c) -- (\b);
            \draw[example arc] (c3) -- (b3);
            \draw[example arc] (c3) -- (b4);
            \draw[example arc] (c4) -- (b4);
            \node at (-1.52,-2.45) {\textbf{(a)}};
        \end{scope}

        \begin{scope}[xshift=4.6cm]
            \node[component,minimum size=5.8mm] (s1) at (-1.6, 1.00) {$s_{X_1}$};
            \node[component,minimum size=5.8mm,draw=groupb,fill=groupb] (s2) at (-1.6, 0.00) {$s_{X_2}$};
            \node[component,minimum size=5.8mm,draw=groupc,fill=groupc] (s3) at (-1.6,-1.00) {$s_{X_3}$};
            \node[gate vertex] (h1) at (0.6, 1.50) {$b_1$};
            \node[gate vertex] (h2) at (0.6, 0.50) {$b_2$};
            \node[gate vertex] (h3) at (0.6,-0.50) {$b_3$};
            \node[gate vertex] (h4) at (0.6,-1.50) {$b_4$};
            \foreach \b in {h1,h2,h3}
                \draw[incidence] (s1) -- (\b);
            \draw[incidence] (s2) -- (h3);
            \draw[incidence] (s2) -- (h4);
            \draw[incidence] (s3) -- (h4);
            \node at (-2.25,1.76) {$H$};
            \node at (-0.5,-2.45) {\textbf{(b)}};
        \end{scope}
    \end{tikzpicture}
    \caption{\textbf{(a)} The interior components of a piece $P$ and their out-neighbors in $\partial P$. The two blue components have the same out-neighbors and form one group. \textbf{(b)} The bipartite graph $H$ of \Cref{lem:grouping}, with one vertex $s_X$ per group.}
    \label{fig:groups}
\end{figure}

Only out-neighbors count, since a shortest path leaves $X$ for the last time along an arc into an out-neighbor (\Cref{lem:last-exit}).

The algorithm computes a shortest-path tree in $G-X$ from every gate of every group.
Summing $|N^+(C)\setminus C|$ over components $C$ instead of groups can be linear in $n$, which would make the total time of these computations quadratic.
The Grouping Lemma below shows that the number of gates of all groups is small.

\begin{lemma}[Grouping Lemma]\label{lem:grouping}
$\sum_{X\in\mathcal X}|\partial X|=O\bigl(\sum_P|\partial P|\bigr)$.
\end{lemma}

\begin{proof}
Fix a piece $P$.
In the underlying undirected graph, contract one component of each group $X$ of $P$ to a vertex $s_X$.
Keep the vertices $A=\partial P$ and $R=\{s_X:\partial X\ne\emptyset\}$ and only the edges $s_Xb$ with $b\in\partial X$ (\Cref{fig:groups}\textbf{(b)}).
The resulting bipartite graph $H$ is $K_h$-minor-free, and the neighborhoods $N_H(s_X)=\partial X$ are pairwise distinct.

Since $K_h$-minor-free graphs have bounded expansion, the neighborhood bound of Reidl et al.~\cite[Theorem~1]{reidl2019characterising} applied to $A$ in $H$ gives $O(|A|)$ such neighborhoods.
Thus $|R|=O(|A|)$, and \Cref{lem:sparse} gives
\[
\sum_{X\text{ in }P}|\partial X|=|E(H)|\le c_h(|A|+|R|)=O(|\partial P|).
\]
Summing over the pieces completes the proof.
\end{proof}

By \Cref{lem:grouping,lem:division}, $\sum_{X\in\mathcal X}|\partial X|=O(n/\sqrt r)$.

\begin{lemma}[Last-Exit Lemma]\label{lem:last-exit}
For every $X\in\mathcal X$, $u\in X$ and $y\in V\setminus X$, $d(u,y)=\min_{b\in\partial X}\{d(u,b)+d_{G-X}(b,y)\}$.
\end{lemma}

\begin{proof}
For every $b\in\partial X$, $d(u,b)+d_{G-X}(b,y)\ge d(u,b)+d(b,y)\ge d(u,y)$.
For the other direction, consider a shortest path from $u$ to $y$.
Let $v$ be its last vertex in $X$ and $b$ the successor of $v$.
The vertex $b$ is an out-neighbor of the component of $v$ and $b\notin X$, so $b\in\partial X$.
The part of the path after $b$ avoids $X$.
Hence $d(u,y)\ge d(u,b)+d_{G-X}(b,y)$.
\end{proof}

The algorithm uses \Cref{lem:last-exit} in the following form.

\begin{corollary}[Union identity]\label{cor:union}
For $X\in\mathcal X$, $u\in X$ and $L\in\RR$,
\[
\{y\in V\setminus X:d(u,y)\le L\}=\bigcup_{b\in\partial X,\,d(u,b)<+\infty}N^{L-d(u,b)}_{G-X}[b].
\]
\end{corollary}

\begin{proof}
By \Cref{lem:last-exit}, $d(u,y)\le L$ if and only if $d_{G-X}(b,y)\le L-d(u,b)$ for some $b\in\partial X$.
\end{proof}

\section{A removed component is an extra branch set}\label{sec:dimension}
For a group $X$, we bound the dual VC dimension of the balls around its gates in $G-X$ by $h-2$, one less than the bound $h-1$ for balls in $G$.
Let $\mathcal S_X=\{N^t_{G-X}[b]:b\in\partial X,\,t\in\RR\}$ be the set system of these balls over the ground set $V\setminus X$.
Rooted minors built from shortest paths between shattered vertices and ball centers go back to Chepoi, Estellon, and Vaxès~\cite{chepoi2007covering}, Le and Wulff-Nilsen~\cite{le2024vc}, and Karczmarz and Zheng~\cite[Theorem~2.5]{karczmarz2025subquadratic}, in which the branch sets contain the ball centers.

In $G-X$ each cell in the minor construction contains its gate.
Restoring any one component of $X$ gives another branch set adjacent to every cell through its gate.
This mirrors the distance patterns of vertices on one face of a planar graph~\cite{li2019planar}.
A removed component plays the role of a vertex placed inside such a face and joined to all its vertices.

\paragraph{Cells.}
\begin{definition}[Cells]\label{def:cells}
Let $X\in\mathcal X$, $b_1,\dots,b_k\in\partial X$, $t_1,\dots,t_k\in\RR$ and $S_j=N^{t_j}_{G-X}[b_j]$.
For $v\in V\setminus X$ let $\Phi_j(v)=d_{G-X}(b_j,v)-t_j$.
Thus $v\in S_j$ if and only if $\Phi_j(v)\le0$.
Let $V'$ be the set of vertices reachable from some $b_j$.
For $v\in V'$, let $\iota(v)$ be the smallest index $j$ minimizing $\Phi_j(v)$, and let $\mathrm{Cell}_j=\{v\in V':\iota(v)=j\}$.
The cells are pairwise disjoint and avoid $X$.
\end{definition}

\begin{lemma}[Removed-Component Lemma]\label{lem:removed-component}
Let $X\in\mathcal X$ and $S_j=N^{t_j}_{G-X}[b_j]$ with $b_j\in\partial X$ and $t_j\in\RR$, for $j=1,\dots,k$.
If
\begin{align*}
&S_j\setminus\bigcup_{i\ne j}S_i\ne\emptyset &&\text{for every }j,\\
&(S_i\cap S_j)\setminus\bigcup_{l\notin\{i,j\}}S_l\ne\emptyset &&\text{for every }i<j,
\end{align*}
then $G$ has a $K_{k+1}$ minor.
\end{lemma}

\begin{proof}
Let $z_j$ be an element of the first set and $y_{ij}$ an element of the second.

\begin{claim}\label{claim:cell-path}
For $v\in\mathrm{Cell}_j$ and $w$ on a shortest path from $b_j$ to $v$ in $G-X$, $w\in\mathrm{Cell}_j$.
\end{claim}
\begin{proof}
Let $d_X=d_{G-X}$.
Then $\Phi_j(w)=\Phi_j(v)-d_X(w,v)$.
Let $i\ne j$.
The triangle inequality gives $\Phi_i(v)\le\Phi_i(w)+d_X(w,v)$, and $\Phi_j(v)\le\Phi_i(v)$ with strict inequality if $i<j$.
Hence $\Phi_j(w)\le\Phi_i(v)-d_X(w,v)\le\Phi_i(w)$, strictly if $i<j$.
So $j$ is the smallest minimizing index at $w$.
\end{proof}

Since $\Phi_j(z_j)\le0<\Phi_i(z_j)$ for $i\ne j$, $z_j\in\mathrm{Cell}_j$.
Applying \Cref{claim:cell-path} to a shortest path from $b_j$ to $z_j$ gives $b_j\in\mathrm{Cell}_j$, and applying it to a shortest path from $b_j$ to any $v\in\mathrm{Cell}_j$ shows that every cell is connected.

\begin{claim}\label{claim:cells-adjacent}
For $i<j$, the cells $\mathrm{Cell}_i$ and $\mathrm{Cell}_j$ are adjacent.
\end{claim}
\begin{proof}
Let $y=y_{ij}$, $d_X=d_{G-X}$, and let $Q$ be a shortest path from $b_j$ to $y$ in $G-X$ and $w\in Q$.
Since $y\in S_j$, $\Phi_j(w)=\Phi_j(y)-d_X(w,y)\le-d_X(w,y)$.
For $l\notin\{i,j\}$, $y\notin S_l$ gives $\Phi_l(y)>0$, and so $\Phi_l(w)\ge\Phi_l(y)-d_X(w,y)>-d_X(w,y)\ge\Phi_j(w)$.
Hence $\iota(w)\in\{i,j\}$ for every $w\in Q$, and symmetrically for a shortest path $Q'$ from $b_i$ to $y$.
If $\iota(y)=i$, the path $Q$ starts in $\mathrm{Cell}_j$ (as $b_j\in\mathrm{Cell}_j$), ends in $\mathrm{Cell}_i$, and lies in $\mathrm{Cell}_i\cup\mathrm{Cell}_j$, so one of its edges joins the two cells.
If $\iota(y)=j$, the same holds for $Q'$.
\end{proof}

Finally, let $C$ be a component of $X$ (\Cref{fig:extra-branch}).
Every $b_j$ is a gate of $X$, so $b_j\in N^+(C)$ and $C$ is adjacent to $\mathrm{Cell}_j\ni b_j$.
The set $C$ is connected and disjoint from all cells.
So $\mathrm{Cell}_1,\dots,\mathrm{Cell}_k,C$ are $k+1$ pairwise disjoint connected sets that are pairwise adjacent, and hence form a $K_{k+1}$ minor.
\end{proof}

\begin{corollary}[Dimension of removed-component balls]\label{cor:dimension}
For every $X\in\mathcal X$, the dual VC dimension of $\mathcal S_X$ is at most $h-2$, and so $\pi^*_{\mathcal S_X}(k)=O(k^{h-2})$.
\end{corollary}

\begin{proof}
Let $S_1,\dots,S_k\in\mathcal S_X$ be dual shattered.
The pattern $\{j\}$ gives an element of $S_j$ and of no other $S_i$, and the pattern $\{i,j\}$ gives an element that lies in $S_i$ and $S_j$ and in no other $S_l$.
By \Cref{lem:removed-component}, $G$ has a $K_{k+1}$ minor, so $k+1\le h-1$.
The bound on $\pi^*_{\mathcal S_X}$ is \Cref{lem:sauer-shelah}.
\end{proof}

\colorlet{ballb}{orange!80!black}
\begin{figure}[t]
    \centering
    \begin{tikzpicture}[x=1.15cm,y=0.75cm,font=\small,
        ball/.style={rounded corners=3pt,line width=0.6pt,fill opacity=0.16}]
        \path[ball,draw=figureblue,fill=figureblue] (0.6,0.6) rectangle (2.4,4.4);
        \path[ball,draw=ballb,fill=ballb] (0.68,0.68) rectangle (4.32,3.32);
        \foreach \i in {1,...,4}
            \foreach \j in {1,...,4}
                \node[target vertex] at (\i,\j) {};
        \foreach \i in {1,...,4} {
            \node[font=\scriptsize] at (\i,0.2) {$\i$};
            \node[font=\scriptsize] at (0.3,\i) {$\i$};
        }
        \node at (2.5,-0.25) {$a_1$};
        \node at (-0.05,2.5) {$a_2$};
        \node[font=\scriptsize] at (1.5,4) {$\{1\}$};
        \node[font=\scriptsize] at (3.5,4) {$\emptyset$};
        \node[font=\scriptsize] at (1.5,2) {$\{1,2\}$};
        \node[font=\scriptsize] at (3.5,2) {$\{2\}$};
        \node[text=figureblue,anchor=south] at (1.5,4.45) {$N^{1+2/5}_{G-X}[b_1]$};
        \node[text=ballb,anchor=west] at (4.4,2) {$N^{1+3/5}_{G-X}[b_2]$};
    \end{tikzpicture}
    \caption{The targets $y_{\mathbf a}$ of \Cref{rem:tight-dimension} for $\ell=4$ and fixed $a_3,\dots,a_s$, drawn at position $(a_1,a_2)$. The balls around $b_1$ (blue) and $b_2$ (orange) are a prefix of the columns and a prefix of the rows, so the targets realize all four patterns.}
    \label{fig:tight-dimension}
\end{figure}

The bound $h-2$ is tight.

\begin{remark}[Tightness of the dimension]\label{rem:tight-dimension}
Let $s=h-2$ and $\ell\ge2$, and take the complete bipartite graph with the gates $b_1,\dots,b_s$ on one side and $x$ and the targets $y_{\mathbf a}$ for $\mathbf a\in\{1,\dots,\ell\}^s$ on the other.
Divide it into the piece $\{x,b_1,\dots,b_s\}$ and pieces that consist of $b_1,\dots,b_s$ and at most $\ell$ targets each.
Every piece has the boundary $\{b_1,\dots,b_s\}$, and $X=\{x\}$ is a group with the gates $b_1,\dots,b_s$.
A $K_h$ minor has at most one branch set without a gate, since two such sets are not adjacent, and so it needs $h-1>s$ gates.
Hence the graph is $K_h$-minor-free.

Give the edge $b_iy_{\mathbf a}$ weight $1+a_i/(\ell+1)$ and the edges at $x$ weight one.
In $G-X$, every direct edge has weight below $2$ and every other route weighs at least $3$, so $d_{G-X}(b_i,y_{\mathbf a})=1+a_i/(\ell+1)$.
For $1\le c<\ell$, the ball of radius $1+c/(\ell+1)$ around $b_i$ consists of $b_i$ and the targets with $a_i\le c$ (\Cref{fig:tight-dimension}).
For $c=1$, the $s$ balls around $b_1,\dots,b_s$ are dual shattered, since $y_{\mathbf a}$ with $a_i=1$ for $i\in T$ and $a_i=2$ otherwise lies in exactly the balls of $T$.
So $\mathcal S_X$ has dual VC dimension $h-2$.
\end{remark}

\begin{remark}[Tightness for every division]\label{rem:every-division}
Choosing the division after seeing this graph cannot lower the dimension.
Take $\ell$ even in \Cref{rem:tight-dimension}, so $n=\ell^s+s+1$, and consider any division as in \Cref{lem:division} with $r=o(n)$ and $r\to\infty$.
Each $b_i$ must be a boundary vertex, since a piece containing $b_i$ in its interior would have to contain all $\ell^s+1$ of its neighbors.
There are $O(n/\sqrt r)=o(n)$ boundary vertices, so some targets are interior.
Every interior group $X$ lies on the independent side of the bipartite graph and has all $s$ vertices $b_i$ as gates.

Take the threshold $c=\ell/2$, so the ball at $b_i$ contains exactly the targets with $a_i\le c$.
Each coordinate has $\ell/2$ choices on either side of the threshold, giving exactly $(\ell/2)^s$ target witnesses for each membership pattern.
Deleting $X$ removes only $O(r)=o(\ell^s)$ targets and preserves the direct edge from each gate to every surviving target.
These edges remain shortest, so every pattern still has a witness in $G-X$.
Thus every interior group of every such division has dual VC dimension $h-2$.
\end{remark}

\section{One ordering per group}\label{sec:orderings}

The algorithm of \Cref{sec:algorithm} needs, for every group $X$, one ordering of $V\setminus X$ in which every ball $N^t_{G-X}[b]$ with $b\in\partial X$ is a union of few runs.
Such a ball is a prefix of the sorted array $f_b=d_{G-X}(b,\cdot)$.
Orderings in which every set of a system of bounded dual shatter dimension has few crossings exist by the classical results on spanning paths with low crossing number~\cite{chazelle1989quasi,matousek1991spanning,welzl1992spanning}, and Csik\'os and Mustafa~\cite{csikos2026lowcrossing} recently gave faster randomized constructions.

The new part of \Cref{lem:prefix-ordering} is a deterministic construction for systems of prefixes in time nearly linear in the total size of the arrays, which is what the total running time $\Ot(n\sum_X|\partial X|)$ of the orderings allows.
The recursion on representatives follows Chan et al.~\cite{chan2025diameter}.
At each step we greedily choose a prefix and split the current classes along it.

\begin{lemma}[Prefix-Ordering Lemma]\label{lem:prefix-ordering}
Let $Y$ be a set, and let $f_b:Y\to\RR\cup\{+\infty\}$ be given as an array for each of $\kappa$ centers $b$.
Let $\mathcal S$ consist of all prefixes $S(b,t)=\{y\in Y:f_b(y)\le t\}$ with $t\in\RR$.
If $\pi^*_{\mathcal S}(j)\le c_0j^\beta$ for every $j\ge1$, for constants $c_0$ and $\beta\ge2$, then an ordering $\lambda$ of $Y$ with
\[
|\mathrm{Rep}_\lambda(S)|=O\bigl(|Y|^{1-1/\beta}\log(2|Y|)\bigr)\qquad\text{for every }S\in\mathcal S
\]
can be computed deterministically in $\Ot(|Y|\kappa)$ time.
\end{lemma}

We apply the lemma with $Y=V\setminus X$, the centers $\partial X$, and $f_b=d_{G-X}(b,\cdot)$.
By \Cref{cor:dimension}, $\pi^*_{\mathcal S}(j)=O(j^{h-2})$ for these prefixes.

The ordering is built by a recursion on representatives.
At each level we split the current ground set into few classes, such that for every prefix the smaller sides of the classes have small total size.
We keep one representative per class, order the representatives recursively, and list every class next to its representative.

\begin{proof}
First, we choose the classes of one level.
Second, we count the crossings that a level adds.
Third, we show that the level is computed in $\Ot(M\kappa)$ time for $M$ elements.

\paragraph{Choosing the classes.}
Let $Z\subseteq Y$ be the ground set of a level, with $M=|Z|$.
For a partition $\mathcal P$ of $Z$ and $S\in\mathcal S$, let
\[
D_{\mathcal P}(S)=\sum_{C\in\mathcal P}\min\{|C\cap S|,|C\setminus S|\},
\qquad
\rho=\frac{(M/(2c_0))^{1/\beta}}{\log_2(2|Y|)}.
\]
If $\rho<1$, the level orders $Z$ arbitrarily.
Otherwise, start with $\mathcal P=\{Z\}$.
While some $S\in\mathcal S$ has $D_{\mathcal P}(S)>M/\rho$, choose such an $S$ with maximum $D_{\mathcal P}(S)$ and split every class of $\mathcal P$ along $S$.

Consider $\Psi(\mathcal P)=\sum_{C\in\mathcal P}|C|\log_2|C|$.
A class that splits into parts of sizes $a\ge s>0$ decreases $\Psi$ by
\[
a\log_2(1+s/a)+s\log_2(1+a/s)\ge s.
\]
The values $s$ of the split classes sum to $D_{\mathcal P}(S)$.
So every chosen set decreases $\Psi$ by more than $M/\rho$.

Since $\Psi$ starts at $M\log_2M$ and stays non-negative, fewer than $\rho\log_2M\le\rho\log_2(2|Y|)$ sets are chosen.
The final classes are the classes of the chosen sets, so by $\pi^*_{\mathcal S}(j)\le c_0j^\beta$ there are at most $c_0(\rho\log_2(2|Y|))^\beta=M/2$ of them.
At the end, $D_{\mathcal P}(S)\le M/\rho$ for every $S\in\mathcal S$, since splitting only decreases $D$.

Let $Z'$ contain one representative per class, and let $\lambda'$ be the ordering of $Z'$ that the recursion returns.
The recursion starts with $Z_0=Y$, and each level has at most half the elements of the previous one.
It stops at a level with $\rho<1$, that is, with $O(\log^\beta(2|Y|))$ elements.

\colorlet{crossing}{red!75!black}
\begin{figure}[t]
    \centering
    \begin{tikzpicture}[x=0.62cm,y=1cm,font=\small,
        inS/.style={circle,fill=black,inner sep=0pt,minimum size=4.2pt},
        outS/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=4.2pt,line width=0.5pt},
        rep/.style={circle,draw=black!70,inner sep=0pt,minimum size=8.5pt,line width=0.5pt},
        class/.style={rounded corners=3pt,draw=black!40,fill=black!4},
        tick/.style={draw=crossing,line width=1.1pt}]
        \foreach \first/\last/\name in {0/2/C_1,3.6/5.6/C_2,7.2/9.2/C_3,10.8/12.8/C_4} {
            \path[class] (\first-0.42,-0.3) rectangle (\last+0.42,0.3);
            \node at ({(\first+\last)/2},0.55) {$\name$};
            \node[rep] at (\first,0) {};
        }
        \foreach \x/\s in {0/inS,1/inS,2/inS, 3.6/inS,4.6/inS,5.6/outS, 7.2/inS,8.2/outS,9.2/inS, 10.8/outS,11.8/outS,12.8/outS}
            \node[\s] at (\x,0) {};
        \foreach \x in {5.1,6.4,7.7,8.7,10.0}
            \draw[tick] (\x,-0.2) -- (\x,0.2);
        \node[anchor=east] at (-0.6,0) {$\lambda$};

        \foreach \x/\s in {0/inS,3.6/inS,7.2/inS,10.8/outS} {
            \node[\s] (r\x) at (\x,-1.2) {};
            \node[rep] at (\x,-1.2) {};
            \draw[densely dashed,black!45] (\x,-0.3) -- (\x,-1.02);
        }
        \draw[tick] (10.0,-1.4) -- (10.0,-1.0);
        \node[anchor=east] at (-0.6,-1.2) {$\lambda'$};
    \end{tikzpicture}
    \caption{One level of the ordering and a prefix $S$ (filled dots). Each class lists its representative (ringed) first. The crossings (red) lie inside split classes or between classes, where they are charged to the split class before them ($C_2$) or to a crossing of the representatives in $\lambda'$ ($C_3$ and $C_4$).}
    \label{fig:ordering-level}
\end{figure}

\paragraph{Counting crossings.}
Order each class with its representative first and the other elements arbitrarily.
List the classes in the order of their representatives in $\lambda'$.
This is the ordering $\lambda$ of $Z$.
For an ordering and $S\in\mathcal S$, two consecutive elements are a \emph{crossing} if exactly one of them lies in $S$, and $\mathrm{cr}(\cdot)$ is the number of crossings.
Fix $S$.
We bound $\mathrm{cr}(\lambda)$ by splitting its consecutive pairs into two kinds (\Cref{fig:ordering-level}).
\begin{itemize}
\item \emph{Pairs inside a class $C$.}
Each crossing contains an element of the smaller side of $C$, and every element lies in at most two pairs.
So $C$ contains at most $2\min\{|C\cap S|,|C\setminus S|\}$ crossings, and all classes together contain at most $2D_{\mathcal P}(S)$.
\item \emph{Pairs between two classes.}
Let $x$ be the last element of a class with representative $a$, and let $a'$ be the representative of the next class, which is its first element.
If $x,a'$ form a crossing and $x,a$ lie on the same side of $S$, then $a,a'$ form a crossing in $\lambda'$.
Otherwise, a crossing between $x$ and $a'$ leaves a class split by $S$.
Each class has at most one outgoing consecutive pair, so the split classes account for at most $D_{\mathcal P}(S)$ such crossings in addition to those charged to $\lambda'$.
\end{itemize}
Hence $\mathrm{cr}(\lambda)\le\mathrm{cr}(\lambda')+3D_{\mathcal P}(S)\le\mathrm{cr}(\lambda')+3M/\rho$.
In \Cref{fig:ordering-level}, $C_2$ and $C_3$ each have one element outside $S$, and the other classes lie entirely on one side, so $D_{\mathcal P}(S)=2$.
There are three crossings inside classes.
The crossing from $C_2$ to $C_3$ is charged to $C_2$, whose last element is outside $S$ although its representative is inside.
The crossing from $C_3$ to $C_4$ is already present in $\lambda'$.

Here $\mathrm{cr}(\lambda')$ counts the crossings of $S\cap Z'$ in $\lambda'$, and the guarantee of the recursion holds for the traces of all $S\in\mathcal S$.
Let $M_i$ and $\rho_i$ be the size and the parameter of level $i$, so $M_i\le |Y|/2^i$ and
\[
M_i/\rho_i=(2c_0)^{1/\beta}M_i^{1-1/\beta}\log_2(2|Y|).
\]

Summing over the levels, and adding the $O(\log^\beta(2|Y|))$ crossings of the last level, we get
\[
\mathrm{cr}(\lambda_0)=O\Bigl(\log(2|Y|)\sum_{i\ge0}(|Y|/2^i)^{1-1/\beta}+\log^\beta(2|Y|)\Bigr)=O\bigl(|Y|^{1-1/\beta}\log(2|Y|)\bigr).
\]
The sum is geometric with ratio at most $2^{-1/2}$ since $\beta\ge2$.
The same bound holds for every $S\in\mathcal S$, and $|\mathrm{Rep}_\lambda(S)|\le\mathrm{cr}(\lambda)+1$.

\paragraph{The level in $\Ot(M\kappa)$ time.}
Values $+\infty$ exceed every threshold $t\in\RR$.
The prefixes of a center $b$ over $Z$ are given by the distinct finite values of $f_b$ on $Z$, which we call thresholds.
For each center $b$, a segment tree over the thresholds stores $D_{\mathcal P}(S(b,t))$ for every threshold $t$, and supports adding to a range and reading the maximum.
Every class stores, for each center, its values in an order-statistic tree.

The two kinds of trees serve different purposes.
For a chosen center and threshold, the class trees let us enumerate the elements that change class.
For the next choice of a prefix we need the new scores at \emph{all} centers and thresholds.
The following claim shows that moving an element changes the scores on at most two threshold intervals per center for each affected class.

\begin{claim}\label{claim:split-counts}
Moving one element from a class to another changes the stored values in $\Ot(\kappa)$ time.
\end{claim}
\begin{proof}
Inserting an element of value $x$ at center $b$ into a nonempty class of size $j$ changes only the contribution of that class.
Let $\ell$ and $v$ be the values of ranks $\lceil j/2\rceil$ and $\lfloor j/2\rfloor+1$ among the old values, where $+\infty$ is larger than every threshold.
Let $c$ be the number of old values at most a threshold $t$, so the contribution is $\min\{c,j-c\}$.

For $t\ge x$ it becomes $\min\{c+1,j-c\}$, which is larger by one if and only if $2c+1\le j$, that is, if and only if $t<\ell$.
For $t<x$ it becomes $\min\{c,j+1-c\}$, which is larger by one if and only if $2c>j$, that is, if and only if $v\le t$.
So the contribution increases by one exactly on the thresholds in $[x,\ell)\cup[v,x)$, where an interval with reversed endpoints is empty.
Two range additions per center implement this.
Deleting an element is the reverse of inserting it into the remaining class.
We do this at each of the $\kappa$ centers.
\end{proof}

\begin{claim}\label{claim:split}
Splitting all classes along a chosen $S(b,t)$ takes $\Ot(\kappa)$ time plus $\Ot(\kappa)$ per element that changes its class.
\end{claim}
\begin{proof}
For each center $b$, we store in a segment tree the interval $[\min_Cf_b,\max_Cf_b)$ of every class $C$.
A class $C$ is split by $S(b,t)$ if and only if $t$ lies in its interval, and these classes are reported in logarithmic time plus their number.
For each reported class, the smaller side is a prefix or a suffix of $C$ in the order-statistic tree of $b$, and we enumerate it by rank.
We move its elements into a new class.
Updating the intervals and the stored values at all centers costs $\Ot(\kappa)$ per moved element by \Cref{claim:split-counts}.
\end{proof}

Initializing the trees takes $\Ot(M\kappa)$ time by sorting the values of every center.
Every choice of a set splits at least one class, so there are at most $M$ choices, and finding the maximum over the $\kappa$ trees costs $O(\kappa)$ per choice.
A moved element enters a class of at most half its former size, so at most $M\log_2M$ elements move.
The level takes $\Ot(M\kappa)$ time, and $\sum_iM_i\le2|Y|$ gives $\Ot(|Y|\kappa)$ in total.
\end{proof}

\begin{remark}[Tightness of the ordering]\label{rem:tight-ordering}
The bound $|Y|^{1-1/(h-2)}$ on the number of runs of a ball cannot be improved by any ordering of $V\setminus X$.
Take the graph of \Cref{rem:tight-dimension}, with $s=h-2$ and $N=\ell^s$ targets.
Two targets that differ in coordinate $i$ are separated by one of the $s(\ell-1)$ balls of radius $1+c/(\ell+1)$ around $b_i$, for $1\le c<\ell$.
So in every ordering of $V\setminus X$ restricted to the targets, each of the $N-1$ consecutive pairs is a crossing of some ball, and restricting an ordering does not increase the number of runs of a ball.
Hence every ordering of $V\setminus X$ gives some ball $\Omega(N^{1-1/s})$ runs.
\end{remark}

\section{The algorithm}\label{sec:algorithm}

We describe the algorithm and then prove, in this order, a counting lemma, a selection lemma and the running time.
The corollaries and the signed weights follow.

\Reminder{thm:main}

Let $\beta=h-2$ and $r=n^{1/\beta}$.
The algorithm computes an $r$-division and its groups $\mathcal X$, shortest paths in $G$ from every vertex of $V_{\mathrm{bd}}=\bigcup_P\partial P$, and shortest paths in $G-X$ from every gate of every group $X$.
It also stores the distance table $d(u,y)$ for every piece $P$, $u\in\mathrm{int}(P)$ and $y\in P$ (computed as in the proof of \Cref{lem:running-time}).
Let $V_{\mathrm{in}}=V\setminus V_{\mathrm{bd}}$.
For every group $X$, it builds by \Cref{lem:prefix-ordering} one ordering $\lambda_X$ of $V\setminus X$ for the arrays $f_b=d_{G-X}(b,\cdot)$, $b\in\partial X$.

For every $u\in V_{\mathrm{in}}$ with rank $q_u$ (and $q_u=n$ for the eccentricity), a deterministic selection finds the $q_u$-th smallest distance from $u$ by $O(\log n)$ counts of $|N^L_G[u]|$.
Every count merges the few runs of the balls around the gates in $\lambda_X$.
Every $u\in V_{\mathrm{bd}}$ reads its answer from the sorted row of its own shortest-path computation.
See \Cref{alg:ecc}, which computes the eccentricities.
Replacing $n$ by $q_u$ in its selection step, and the maximum by the $q_b$-th entry of the sorted row for $b\in V_{\mathrm{bd}}$, gives the distance ranks of \Cref{cor:ranks}.

\begin{algorithm2e}[t]
\SetAlgoNoLine
\SetAlgoNoEnd
\caption{$\mathsf{Eccentricities}(G)$}\label{alg:ecc}
Compute an $r$-division of $G$ with $r=n^{1/(h-2)}$ and its groups $\mathcal X$ \\
\ForEach{$b\in V_{\mathrm{bd}}$}{shortest paths in $G$ from $b$, $\ecc(b)\gets\max_yd(b,y)$}
\ForEach{$X\in\mathcal X$, $b\in\partial X$}{shortest paths in $G-X$ from $b$}
Compute the distance table $d(u,y)$ for every piece $P$, $u\in\mathrm{int}(P)$ and $y\in P$, and the sorted list of the finite distances from $u$ to its group \\
\ForEach{$X\in\mathcal X$}{
  $\lambda_X\gets$ ordering of $V\setminus X$ by \Cref{lem:prefix-ordering} for the arrays $d_{G-X}(b,\cdot)$, $b\in\partial X$ \\
  \ForEach{$b\in\partial X$}{build the min/max tree of $d_{G-X}(b,\cdot)$ over $\lambda_X$ and the sorted list of its finite values}
  \ForEach{$u\in X$}{
    select the $n$-th smallest of $d(u,y)$, $y\in V$, by \Cref{lem:selection}, with counts by \Cref{lem:counting}, and set $\ecc(u)$ to it
  }
}
\Return{$\ecc(u)$ for all $u\in V$}
\end{algorithm2e}

\subsection{Counting}

\begin{lemma}[Counting Lemma]\label{lem:counting}
Let $X\in\mathcal X$, let $\lambda_X$ be the ordering of $V\setminus X$ of \Cref{lem:prefix-ordering} for the arrays $d_{G-X}(b,\cdot)$, $b\in\partial X$, and let $u\in X$.
Given these arrays and the distance-table row of $u$, preprocessing takes $\Ot(n|\partial X|)$ time for $X$ and $\Ot(r)$ time for $u$.
For any $L\in\RR$, we can then compute $|N^L_G[u]|$ in $\Ot(1+|\partial X|n^{1-1/\beta})$ time.
\end{lemma}

\begin{proof}
By \Cref{cor:dimension}, $\pi^*_{\mathcal S_X}(k)=O(k^{h-2})$, so \Cref{lem:prefix-ordering} applies with $\beta=h-2$, $|Y|\le n$ and $\kappa=|\partial X|$.
Hence every ball $N^t_{G-X}[b]$, $b\in\partial X$, is a union of $O(n^{1-1/\beta}\log n)$ runs of $\lambda_X$.
For every gate $b$, we store the minimum and maximum of $d_{G-X}(b,\cdot)$ on every node of a balanced binary tree over $\lambda_X$.
This takes $O(n)$ time per gate.

To report the runs of $N^t_{G-X}[b]$, we descend from the root.
We discard a node whose minimum exceeds $t$, report a node whose maximum is at most $t$, and visit the children of every other node.
For a ball with $p$ runs, at most $2p$ consecutive pairs in $\lambda_X$ have exactly one vertex in the ball.
Every node whose children we visit contains such a pair, and at each depth a pair lies in at most one node.
Thus we visit $O((1+p)\log n)$ nodes and can merge adjacent reported intervals in the same time by visiting the left child first.

Let $L\in\RR$.
For every gate $b$ with $d(u,b)<\infty$, we report the runs of $N^{L-d(u,b)}_{G-X}[b]$ and merge all reported intervals.
By \Cref{cor:union}, their total length is $|\{y\in V\setminus X:d(u,y)\le L\}|$ (see \Cref{fig:gate-runs}).
Let $A_0$ be the sorted list of the finite distances $d(u,y)$, $y\in X$, extracted from the table row of $u$ in $\Ot(r)$ time, which is $\Ot(nr)$ over all $u$.
The number of $y\in X$ with $d(u,y)\le L$ is found by binary search in $A_0$.
The cost is $\Ot(1+|\partial X|n^{1-1/\beta})$.
\end{proof}

\subsection{Selection}

\begin{lemma}[Selection Lemma]\label{lem:selection}
Let $X\in\mathcal X$, $u\in X$ and $q\in\{1,\dots,n\}$.
The $q$-th smallest of the $n$ distances $d(u,y)$, $y\in V$, with value $+\infty$ if fewer than $q$ are finite, is computed with $O(\log n)$ counts $|N^L_G[u]|$ and $\Ot(1+|\partial X|)$ additional time, given the distances $d(u,b)$ and the sorted arrays $d_{G-X}(b,\cdot)$ for $b\in\partial X$, and the sorted list of the distances from $u$ to $X$.

\end{lemma}

\begin{proof}
Let $a=\min\{L:|N^L_G[u]|\ge q\}$, with $a=+\infty$ if no such $L$ exists, be the answer.
Let $A_0$ be the list of the proof of \Cref{lem:counting}.
For every gate $b$ with $d(u,b)<\infty$, let $A_b$ be the sorted list of the finite values $d(u,b)+d_{G-X}(b,y)$, $y\in V\setminus X$.
The lists $A_b$ are the lists of $b$ shared by all sources of $X$, shifted by $d(u,b)$ on access.
By \Cref{lem:last-exit}, every finite distance $d(u,y)$ with $y\in V\setminus X$ appears in one of the lists $A_b$, and the finite distances to $y\in X$ are the entries of $A_0$.
Hence $a$ is $+\infty$ or an entry of $A_0$ or of some $A_b$.

The candidates are the entries of $A_0$ and of the lists $A_b$, and we choose them by the weighted-median rule of Frederickson and Johnson~\cite{frederickson1982complexity}, in which the comparison of a candidate $L$ with the answer is the count $|N^L_G[u]|$.
We maintain $\mathit{lo}<a\le\mathit{hi}$, initially with $\mathit{lo}=-\infty$ and $\mathit{hi}=+\infty$.
The \emph{active} entries are those with values strictly between $\mathit{lo}$ and $\mathit{hi}$.
In every list they form a contiguous range.
Let $W$ be their number.
If $W=0$, then $a=\mathit{hi}$, since $a\in(\mathit{lo},\mathit{hi}]$ is $+\infty$ or an entry, and an entry in $(\mathit{lo},\mathit{hi})$ is active.

Otherwise let $L$ be the smallest value such that the nonempty active ranges whose middle entry is at most $L$ have total length at least $W/2$, where the middle entry is the one of rank $\lceil\ell/2\rceil$ in a range of length $\ell$.
We compute $|N^L_G[u]|$.
If it is at least $q$, we set $\mathit{hi}=L$, and otherwise $\mathit{lo}=L$.
The invariant holds because $|N^L_G[u]|\ge q$ if and only if $a\le L$ for each finite candidate $L$.

Every range whose middle entry is at most $L$ has at least half of its entries at most $L$, and these ranges have total length at least $W/2$.
Every range whose middle entry is at least $L$ has at least half of its entries at least $L$, and the ranges whose middle entry is below $L$ have total length less than $W/2$.
So at least $W/4$ active entries are at most $L$, and at least $W/4$ are at least $L$.
Whichever of $\mathit{lo}$ and $\mathit{hi}$ is set to $L$, at least $W/4$ active entries become inactive.
Initially $W\le n(1+|\partial X|)\le n^2$, so $O(\log n)$ counts suffice.
The weighted median and the new ends of the ranges take $O((1+|\partial X|)\log n)$ time per step by sorting the middle entries and binary search in the lists.
\end{proof}

\paragraph{Selection in \Cref{fig:last-exit}.}
Consider the source $u$ and rank $q=8$, the eccentricity in this eight-vertex graph.
The local distances and the shifted gate lists are
\[
 A_0=(0,2),\qquad A_{b_1}=(1,2,2),\qquad
 A_{b_2}=(3,4,4),\qquad A_{b_3}=(7,8,8).
\]
The entries for $y_{12}$ illustrate why we count vertices at a candidate radius.
It is reached through $b_1$ at distance $2$ and through $b_2$ at distance $4$, so both lists contribute an entry at most $4$ for the same vertex.

The first weighted median is $4$, since the middle values are $0,2,4,8$ with weights $2,3,3,3$, respectively.
There are eight list entries at most $4$, but merging the runs gives five distinct vertices outside $X$ (\Cref{fig:gate-runs}), and $u,v$ bring the count to seven.
Thus $\mathit{lo}$ becomes $4$, leaving only $(7,8,8)$ active.
The next count at $8$ reaches all eight vertices, and the final count at $7$ does as well, giving $\ecc(u)=7$.

\subsection{Running time}

\begin{lemma}[Running Time]\label{lem:running-time}
\Cref{alg:ecc} on an $n$-vertex $K_h$-minor-free digraph with non-negative real edge weights, with the selection of a prescribed rank $q_u$ for every $u\in V_{\mathrm{in}}$, runs deterministically in $\Ot(n^{2-1/(2h-4)})$ time.
\end{lemma}

\begin{proof}
Let $r=n^{1/\beta}$ with $\beta=h-2\ge3$.
By \Cref{lem:division,lem:grouping}, $|V_{\mathrm{bd}}|\le\sum_P|\partial P|=O(n/\sqrt r)$ and $\sum_X|\partial X|=O(n/\sqrt r)$.
Since $|X|=O(r)$, this gives $\sum_X|X||\partial X|=\Ot(n\sqrt r)$.
The costs are as follows.
\begin{itemize}
\item Shortest paths in $G$ from $V_{\mathrm{bd}}$, including the sorted rows of the boundary sources: $\Ot(n^2/\sqrt r)=\Ot(n^{2-1/(2\beta)})$.
\item Shortest paths in $G-X$ from the gates: $\Ot(n\sum_X|\partial X|)=\Ot(n^2/\sqrt r)=\Ot(n^{2-1/(2\beta)})$.
\item Orderings, trees and sorted gate lists: $\Ot(\sum_Xn|\partial X|)=\Ot(n^2/\sqrt r)=\Ot(n^{2-1/(2\beta)})$ by \Cref{lem:prefix-ordering,lem:counting}.
\item Selections: by \Cref{lem:counting,lem:selection}, $\Ot(\sum_X|X|(1+|\partial X|n^{1-1/\beta}))=\Ot(n+n\sqrt r\cdot n^{1-1/\beta})=\Ot(n^{2-1/(2\beta)})$.
\item Distance table: $\Ot(nr)=\Ot(n^{1+1/\beta})$.
\item The $r$-division and the groups: $\Ot(n^{3/2})$, where the groups are found by computing the components of the interiors and sorting their sets of out-neighbors.
\end{itemize}
For the distance table we need distances in $G$ even when both endpoints lie in $P$.
The boundary computations give $d(b,b')$ for every ordered pair of boundary vertices, so we can account for paths that leave $P$ without running a shortest-path computation in all of $G$ from each interior source.
Let $G_P$ be $G[P]$ with an additional arc $b\to b'$ of weight $d(b,b')$ for every ordered pair $b,b'\in\partial P$ at finite distance.
A shortest path in $G$ between two vertices of $P$ leaves $P$ only through boundary vertices and re-enters it through boundary vertices, so each excursion outside $P$ can be replaced by one such arc.
Conversely, each added arc expands to a path of the same weight in $G$.
Hence $d_{G_P}(u,y)=d(u,y)$ for all $u,y\in P$.

By \Cref{lem:sparse}, $G[P]$ has $O(r)$ arcs, and $|\partial P|^2=O(r)$.
Thus a Dijkstra computation in $G_P$ takes $\Ot(r)$ time per interior source, or $\Ot(nr)$ over all pieces.
Since $\beta\ge3$, we have $1+1/\beta\le2-1/(2\beta)$ and $3/2\le2-1/(2\beta)$, so the total is $\Ot(n^{2-1/(2\beta)})=\Ot(n^{2-1/(2h-4)})$.
\end{proof}

\Cref{lem:counting,lem:selection,lem:running-time} with $q_u=n$ prove \Cref{thm:main}, since the $n$-th smallest of the $n$ distances from $u$ is $\ecc(u)$, possibly $+\infty$.

\subsection{Distance ranks}

\Reminder{cor:ranks}

\begin{proof}
Run the selection of \Cref{lem:selection} with the rank $q_u$ in place of $n$ for every $u\in V_{\mathrm{in}}$, and read the rank $q_u$ from the sorted row of the shortest-path computation for $u\in V_{\mathrm{bd}}$.
The running time is that of \Cref{lem:running-time}.
\end{proof}

\Reminder{cor:online-ranks}

\begin{proof}
The orderings, the min/max trees, the sorted gate lists, the distance table, the sorted lists $A_0$ of \Cref{lem:counting}, and the sorted rows of the boundary sources do not depend on the ranks.
Computing them costs $\Ot(n^2/\sqrt r+nr)$ by the proof of \Cref{lem:running-time}, which is $\Ot(n^{2-1/(2h-4)})$ for $r=n^{1/\beta}$.
For a query $(u,q)$ with $u\in V_{\mathrm{in}}$, the selection of \Cref{lem:selection} costs $\Ot(1+|\partial X|n^{1-1/\beta})$ by \Cref{lem:counting}, where $|\partial X|\le|\partial P|=O(\sqrt r)=O(n^{1/(2\beta)})$.
This is $\Ot(n^{1-1/(2\beta)})$.
For $u\in V_{\mathrm{bd}}$, the answer is read from the sorted row.
\end{proof}

\subsection{Terminals}

\begin{lemma}[Terminals]\label{lem:terminals}
Let $T\subseteq V$, and let $q_u\in\{1,\dots,|T|\}$ for every $u\in V$.
There is a deterministic algorithm that computes, for every $u\in V$, the $q_u$-th smallest of the $|T|$ distances $d(u,y)$, $y\in T$, with value $+\infty$ if fewer than $q_u$ are finite, in $\Ot(\min\{n|T|,\,n^{3/2}|T|^{(h-3)/(2h-4)}\})$ time.
If $|T|\ge n^{(h-2)/(h-1)}$, then after a deterministic preprocessing in $\Ot(n^{3/2}|T|^{(h-3)/(2h-4)})$ time, given $u\in V$ and $q\in\{1,\dots,|T|\}$, the $q$-th smallest of these distances is computed in $\Ot(n^{1/2}|T|^{(h-3)/(2h-4)})$ time.
\end{lemma}

\begin{proof}
For the bound $n|T|$, run Dijkstra from every terminal in the reversed graph and sort the distances of every vertex.
For the second bound, run \Cref{alg:ecc} with $r=n/|T|^{1-1/\beta}$, which balances $n^2/\sqrt r$ against $n\sqrt r\,|T|^{1-1/\beta}$, and the ground set $T\setminus X$ in place of $V\setminus X$.
For a source $u\in X$, the local list contains the finite distances to $T\cap X$.
The gate lists and the ordering use $T\setminus X$, with the same shifts $d(u,b)$ for all reachable gates $b\in\partial X$.
The count is therefore $|N^L_G[u]\cap T|$, and for boundary sources we sort the distances to $T$ directly.

Restricting the ground set does not increase $\pi^*_{\mathcal S_X}$, so \Cref{lem:prefix-ordering} applies with $|Y|\le|T|$, and the proofs of \Cref{lem:counting,lem:selection,lem:running-time} go through with the ground set $T\setminus X$.
A count costs $\Ot(1+|\partial X||T|^{1-1/\beta})$, so the selections cost $\Ot(n+n\sqrt r\,|T|^{1-1/\beta})=\Ot(n^2/\sqrt r)$ for this $r$, as do the shortest paths and the orderings, and $n^2/\sqrt r=n^{3/2}|T|^{(h-3)/(2h-4)}$.

The second bound is at most $n|T|$ precisely when $|T|\ge n^{\beta/(\beta+1)}=n^{(h-2)/(h-1)}$.
In this range $r\le n^{2/(\beta+1)}\le\sqrt n$ since $\beta\ge3$, so the $\Ot(nr+n^{3/2})$ cost of the distance table and the division is also within the bound.
The structures do not depend on the ranks, so a query $(u,q)$ costs one selection, which is $\Ot(\sqrt r\,|T|^{1-1/\beta})=\Ot(n^{1/2}|T|^{(h-3)/(2h-4)})$ as in the proof of \Cref{cor:online-ranks}.
\end{proof}

\subsection{Signed weights}

\begin{corollary}[Signed weights]\label{cor:signed}
\Cref{thm:main,cor:ranks,cor:online-ranks} hold with the same bounds, deterministically, for real edge weights with no negative cycle.
\end{corollary}

\begin{proof}
Add a temporary source $s$ with a zero-weight arc to each vertex.
The augmented graph excludes $K_{h+1}$ as a minor, since at least $h$ branch sets of any such model would avoid $s$.
Compute $\phi(v)=d(s,v)$ by the algorithm of Mehlhorn and Schmidt~\cite{mehlhorn1983separators}.
Given separators of size $O(\sqrt n)$ for a recursive decomposition, it computes single-source shortest paths with arbitrary real edge weights and no negative cycle in $O(n^{3/2}\log n)$ time.
Since the augmented graph is $K_{h+1}$-minor-free, so are its subgraphs, and Bonnet et al.~\cite[Theorem~2]{bonnet2026separator} compute such separators deterministically in linear time for each subgraph, which is $O(n\log n)$ over a balanced recursion.

Remove $s$ and give each arc $xy$ the non-negative weight $w(xy)+\phi(x)-\phi(y)$, so the reweighted distance from $u$ to $y$ is $d(u,y)+\phi(u)-\phi(y)$.
To cancel the target-dependent term, add a leaf $y'$ at each $y$ with an arc $y\to y'$ of weight $A+\phi(y)$, where $A=-\min_{v\in V}\phi(v)$.
Adding leaves preserves exclusion of $K_h$.

Call the resulting graph $G'$ and its distances $d'$.
The sources remain the original vertices.
In $G'$, with $T=\{y':y\in V\}$,
\[
d'(u,y')=d(u,y)+\phi(u)+A.
\]
Thus the order of the distances from each $u$ to $T$ is preserved, and a rank query in $G'$ returns the answer after subtracting $\phi(u)+A$ from a finite value.
The graph has at most $2n$ vertices, so \Cref{lem:terminals} with $|T|=n$ gives the bounds of \Cref{thm:main,cor:ranks,cor:online-ranks}, and the additional $\Ot(n^{3/2})$ time is dominated.
\end{proof}

\section{Concluding remarks}\label{sec:conclusion}
The construction in \Cref{rem:tight-dimension} attains dual VC dimension $h-2$, and in every ordering some gate ball has $\Omega(n^{1-1/(h-2)})$ runs (\Cref{rem:tight-ordering}).
For every scale $r\le n^{2/(h-2)}$ fixed in advance, there is a graph and a supplied division on which \Cref{alg:ecc} attains its running-time bound up to logarithmic factors (\Cref{sec:tightness}).
At the eccentricities used in \Cref{thm:interval-lower}, the union of the gate balls is a single run even though the algorithm reports many runs for the individual balls.

\paragraph{A second extra branch set.}
Two adjacent branch sets in $X$, each adjacent to all the gates, would lower the dimension bound to $h-3$ by the proof of \Cref{lem:removed-component}.
In the graph of \Cref{rem:every-division}, every interior group is independent and has gate balls of dimension $h-2$ for every division at the scale used by the algorithm.
These groups have only $h-2$ gates, however, so all their selections together cost $\Ot(n^{2-1/(h-2)})$ by \Cref{lem:counting,lem:selection}.
Can one count the unions for groups with many gates fast enough to obtain $\Ot(n^{2-1/(2h-6)})$ time?

\paragraph{$K_5$-minor-free graphs.}
For $h=5$ our running time is $\Ot(n^{11/6})$, while planar digraphs admit the $\Ot(n^{3/2})$-time algorithm of Zheng and Prigan~\cite{zheng2026faster}.
By Wagner's theorem~\cite{wagner1937eigenschaft}, every $K_5$-minor-free graph is a subgraph of a clique-sum of order at most $3$ of planar graphs and copies of the Wagner graph $V_8$.
We leave open whether this decomposition extends the planar bound to $K_5$-minor-free digraphs.

\paragraph{Distance oracles.}
Exact distance oracles with subquadratic space for $K_h$-minor-free graphs also rely on dimension $h-1$~\cite{le2024vc,karczmarz2025subquadratic}.
We leave open whether removed components lower the dimension used by these oracles, which would reduce their space.

\section*{Acknowledgments}
I used Claude and ChatGPT to help develop some of the technical ideas, check arguments, and edit the manuscript.
I verified all proofs.

\bibliography{bibliography}
\pagebreak
\appendix
\section{Tightness of the running-time analysis}\label{sec:tightness}

This appendix shows that the running-time analysis of \Cref{alg:ecc}, with the scale $r$ as a parameter, is tight: for every scale $r\le n^{2/(h-2)}$ fixed in advance, there is a graph and a supplied division on which the algorithm takes the time of the analysis, up to logarithmic factors.

Write $\beta=h-2$.
At the scale $r=n^{1/\beta}$ of \Cref{alg:ecc}, computing the boundary distance rows already takes $\Omega(n^{2-1/(2\beta)})$ time on the square grid.
For larger $r$ we give a graph and a division on which the counts at the true eccentricities force the same lower bound.

\begin{lemma}[Boundary distance rows]\label{lem:grid-rows}
On the bidirected unit square grid with $n$ vertices, every $r$-division with $r=o(n)$ has $\Omega(n/\sqrt r)$ distinct boundary vertices.
Computing their full distance rows takes $\Omega(n^2/\sqrt r)$ time.
\end{lemma}
\begin{proof}
Let $B=\bigcup_P\partial P$.
Each component $C$ of the grid minus $B$ is contained in one piece, so $|C|\le M$ for some $M=O(r)$.

View the grid as a square in the infinite grid.
If $C$ occupies $a$ rows and $b$ columns, at least $2a+2b\ge4\sqrt{|C|}$ grid edges leave $C$, by taking the two ends of each occupied row and column.
Inside the square such an edge ends in $B$.
At most $4\sqrt n$ edges leave the square.
Thus
\[
 \frac{n-|B|}{\sqrt M}\le \sum_C\sqrt{|C|}\le |B|+\sqrt n.
\]
Since $M=o(n)$, this gives $|B|=\Omega(n/\sqrt r)$.
Each boundary row has $n$ finite entries.
\end{proof}

\Cref{rem:tight-ordering} forces many runs in one gate ball.
For a running-time lower bound we need the radii to occur in the algorithm, and we need to sum the runs over gates, sources and groups.
We count each interval reported for a gate before the merge in \Cref{lem:counting}.

\begin{theorem}[Intervals at the eccentricities]\label{thm:interval-lower}
For $n^{1/\beta}\le r\le n$, there is a strongly connected $n$-vertex digraph with positive weights and an $r$-division on which \Cref{alg:ecc}, run with this division, reports
\[
 \Omega\!\left(n^{2-1/\beta}\min\{\sqrt r,n^{1/\beta}\}\right)
\]
intervals at the true eccentricities, for every choice of the group orderings.
The underlying graph has treewidth at most $\beta$.
\end{theorem}
\begin{proof}
We construct groups whose gate balls cut a common set of targets in coordinate prefixes.
Moving a source along an arm changes the prefix at its eccentricity.
To see why this matters, order the targets in any way and consider two consecutive targets.
They differ in some coordinate, so at least one coordinate prefix contains exactly one of them.
Summing over prefixes therefore counts at least one crossing per consecutive pair.
The role of the arms and gates is to make the algorithm report these prefixes repeatedly at radii that its selection procedure actually tests.

\paragraph{The graph and the division.}
For an integer $\ell$ put $N=\ell^\beta$, and first take $\ell\le r\le N$.
Use $\beta$ vertices $a_1,\ldots,a_\beta$ and $N$ targets $y_{\mathbf z}$ indexed by $\mathbf z\in\{1,\ldots,\ell\}^\beta$.
Join $a_j$ and $y_{\mathbf z}$ in both directions with weight $20+z_j/(\ell+1)$.
Set
\[
 g=\min\{\lfloor\sqrt r\rfloor,\lfloor\ell/4\rfloor\},
 \qquad m=\lceil r/\ell\rceil.
\]

Make $\lceil N/r\rceil$ disjoint trees.
Each tree $X$ has a root and $\beta$ bidirected paths of length one from the root to endpoints $e_1,\ldots,e_\beta$.
We call these paths the arms.
On each arm and for each $1\le c<\ell$, place $m$ vertices at distinct distances $t$ from the root satisfying
\begin{equation}\label{eq:arm-threshold}
 c<\ell-2(\ell+1)t<c+1.
\end{equation}
Give each arm edge weight equal to the distance between its endpoints along the arm.

For each arm $j$ add $g$ gates $b_{j,p}$, $0\le p<g$, and the arcs
\[
 e_j\xrightarrow{\,1+p/(\ell+1)\,}b_{j,p}\xrightarrow{\,1\,}a_j .
\]
Add a return path $a_j\to s_j\to e_j$ with both arcs of weight one.
The gates and the vertices $s_j$ are private to this tree.
The return paths make the graph strongly connected.

For each tree take one piece containing the tree, its gates and its vertices $s_j$.
Take a second piece containing those gates, those $s_j$ and all $a_j$.
Partition the targets into $\lceil N/r\rceil$ batches of at most $\lceil r\rceil$ and put each batch in a piece with all $a_j$.
These $O(N/r)$ pieces have size $O(r)$ and $O(\sqrt r)$ boundary vertices each.
The interior of the first piece is exactly $X$, and its gates are precisely the $b_{j,p}$.
The graph has $\Theta(N)$ vertices.

For the treewidth bound, start a tree decomposition with the bag $A=\{a_1,\ldots,a_\beta\}$.
Attach a bag $A\cup\{y_{\mathbf z}\}$ for every target and a bag $A\cup\{x\}$ for every tree root $x$.
Along arm $j$ attach consecutive bags $\{a_j,v,w\}$ for its successive edges $vw$, starting at the bag of $x$.
At the last bag attach $\{a_j,e_j,b_{j,p}\}$ for each $p$ and $\{a_j,e_j,s_j\}$.
This gives width at most $\beta$, so the graph excludes $K_{\beta+2}=K_h$ as a minor.

\paragraph{The balls reported at a source.}
Fix a source $u$ at position $t$ on arm $i$ of $X$.
Its closest vertex of $A$ is $a_i$, at distance $3-t$, by taking gate $b_{i,0}$.
For $j\ne i$ we have
\[
 d(u,b_{j,p})=2+t+\frac{p}{\ell+1}.
\]
Indeed, the path inside the tree goes through the root to $e_j$ and then takes the gate arc.
A path that visits $A$ first costs at least $3-t$ before the return path of length two.

Every target is reachable through $a_i$, and at $y_{(\ell,\ldots,\ell)}$ the final arc has the same weight from every vertex of $A$.
From $a_1$ one can reach any tree root in length $3$, any $a_j$ in length at most $6$, and every nontarget vertex in length at most $7$.
Since $d(u,a_1)\le 3+t$, the farthest distance is
\[
 L=\ecc(u)=3-t+20+\frac{\ell}{\ell+1}.
\]

The selection in \Cref{lem:selection} tests this very value.
Its finite answer is the final $\mathit{hi}$, and it assigns a finite value to $\mathit{hi}$ only after a count at that value.

In $G-X$ a gate $b_{j,p}$ has just one outgoing arc, to $a_j$.
The direct arc from $a_j$ to a target is shortest, since reaching another vertex of $A$ costs at least one and the target arc weights differ by less than one.
Thus $d_{G-X}(b_{j,p},y_{\mathbf z})=1+20+z_j/(\ell+1)$.

For $j\ne i$, reaching $y_{\mathbf z}$ through $b_{j,p}$ costs $23+t+(p+z_j)/(\ell+1)$, whereas $L=23-t+\ell/(\ell+1)$.
Thus this gate covers the target exactly when $p+z_j\le\ell-2(\ell+1)t$.
The right-hand side lies strictly between $c$ and $c+1$ by \eqref{eq:arm-threshold}, and $p+z_j$ is an integer, giving
\begin{equation}\label{eq:reported-prefix}
 y_{\mathbf z}\in N^{L-d(u,b_{j,p})}_{G-X}[b_{j,p}]
 \quad\Longleftrightarrow\quad z_j\le c-p.
\end{equation}
Every gate has indegree zero in $G-X$, so its own vertex belongs only to its ball in this count.
In particular every gate contributes to the union.

\paragraph{Counting the intervals.}
Restrict the ordering of $V\setminus X$ to the targets with all coordinates in $I=\{\lceil\ell/4\rceil,\ldots,\lfloor\ell/2\rfloor\}$.
Each consecutive pair in this ordering differs on a prefix $z_j\le d$ for some $j$ and some $d\in I$ below $\max I$.
Each run accounts for at most two crossings.
Summed over these prefixes, the number of runs is therefore at least $(|I|^\beta-1)/2=\Omega(N)$.
Restricting an ordering can only decrease the number of runs.

Fix $p$.
For each coordinate $j$ use the sources on the next arm, with indices read cyclically.
For each cut $d$ just counted, take $c=d+p$, which lies in $\{1,\ldots,\ell-1\}$.
By \eqref{eq:reported-prefix}, each of the $m$ sources at this level reports the prefix $z_j\le d$ at gate $b_{j,p}$.

These are distinct source and gate reports as $j,d,p$ and the source at its level vary, since the gate $b_{j,p}$ determines $j$ and $p$, the level of the source determines $c$, and hence $d=c-p$.
Summing first over the cuts, then over the $g$ choices of $p$ and the $\lceil N/r\rceil$ trees, gives
\[
 \Omega\!\left(\frac{N}{r}\,m g N\right)
   =\Omega\!\left(\frac{N^2}{\ell}\min\{\sqrt r,\ell\}\right).
\]

To fix the input size, let $C_\beta$ bound the number of vertices of the construction divided by $N$.
Take $\ell=\lfloor(n/C_\beta)^{1/\beta}\rfloor$ and use $\min\{r,N\}$ for the piece parameter above.
Then $N=\Theta(n)$ and this parameter is $\Theta(r)$.
Fill out the graph to $n$ vertices with bidirected unit leaves at $a_1$, in batches of at most $r$ leaves per piece with $a_1$.
Their distances from the sources are below $L$, so all the charged counts persist.
\end{proof}

\begin{corollary}[A distance-rank query]\label{cor:interval-query-lower}
On the construction of \Cref{thm:interval-lower} with $r=n^{1/\beta}$, for every choice of the group orderings there is a query $(u,q)$ with $\min\{q,n-q\}=\Omega(n)$ for which the query procedure of \Cref{cor:online-ranks} reports $\Omega(n^{1-1/(2\beta)})$ intervals.
\end{corollary}
\begin{proof}
Put $\ell'=\lceil3\ell/4\rceil$.
For a source $u$ on arm $i$, let $L'=L-(\ell-\ell')/(\ell+1)$, the distance to $y_{(\ell',\ldots,\ell')}$.
Every target with $z_i\le\ell'$ is within $L'$ through $a_i$.
Every target with all $z_j>\ell'$ is farther, since its last arc enters from $A$ and $a_i$ is closest to $u$.
Both sets have $\Omega(N)$ vertices.
Thus $q=|N_G^{L'}[u]|$ satisfies the rank condition, and its answer is $L'$.

Selection tests $L'$ at this rank.
The right-hand side of \eqref{eq:reported-prefix} becomes $z_j\le c-p-(\ell-\ell')$.
For each cut $d$ used in the proof take $c=d+p+\ell-\ell'$, which is still less than $\ell$ since $d<\lfloor\ell/2\rfloor$ and $p<\lfloor\ell/4\rfloor$.
The same count gives $\Omega(n^{2-1/(2\beta)})$ intervals at these radii over at most $n$ queries.
One query reports the claimed number.
\end{proof}

For $n^{1/\beta}\le r\le n^{2/\beta}$, \Cref{thm:interval-lower} matches the selection term $\Ot(n\sqrt r\,n^{1-1/\beta})$ in the proof of \Cref{lem:running-time}.
For larger $r$, reporting alone can take quadratic time.
Thus for any scale $r=r(n)$ fixed in advance, the worst case over valid supplied divisions is $\Omega(n^{2-1/(2\beta)})$.
For $r\le n^{1/\beta}$ this follows from \Cref{lem:grid-rows} for every division of the grid.\footnote{For a prescribed $n$, take a $\lfloor\sqrt n\rfloor$-square grid and attach the remaining vertices as leaves at a corner.
The boundary argument applies to the grid edges alone.}

At every count charged in \Cref{thm:interval-lower}, the union is all of $V\setminus X$ and has just one run.
In fact, a single shortest-path computation from $y_{(\ell,\ldots,\ell)}$ in the reversed graph gives the eccentricities of all the charged sources.
We leave open whether an algorithm that counts the union directly, or that chooses the scale and division from the input, is faster than \Cref{alg:ecc}.

\end{document}